\documentclass[11pt,letterpaper,abstract=true]{scrartcl}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[UKenglish]{babel}
\usepackage{csquotes}
\usepackage{mathtools}
\usepackage{amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{tabularx}
\usepackage{etoolbox}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\usepackage[
    backend=biber,
    style=alphabetic,
    minalphanames=3,
    maxalphanames=4,
    maxbibnames=99,
    doi=true,
    giveninits=true
]{biblatex}

\hypersetup{
    colorlinks=true,
    linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black,
    pdfkeywords={demand strip packing, approximation algorithms, scheduling},
    pdftitle={A (3/2 + epsilon)-Approximation for Demand Strip Packing in O(n log n) + 2\string^(O-tilde(1/epsilon)) Time},
    pdfauthor={Klaus Jansen and Felix Ohnesorge},
    pdfsubject={Demand strip packing, peak demand minimisation, approximation algorithms}
}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newtheorem*{claim*}{Claim}
\theoremstyle{plain}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\eps}{\varepsilon}
\newcommand{\OPT}{\operatorname{OPT}}

\title{\LARGE A $(3/2+\eps)$-Approximation for Demand Strip Packing\\
  in $O(n\log n)+2^{\widetilde O(1/\eps)}$ Time}
\author{%
    Klaus Jansen\thanks{Kiel University, \href{mailto:kj@informatik.uni-kiel.de}{kj@informatik.uni-kiel.de},
    \url{https://orcid.org/0000-0001-8358-6796}}
    \and
    Felix Ohnesorge\thanks{Kiel University, \href{mailto:foh@informatik.uni-kiel.de}{foh@informatik.uni-kiel.de},
    \url{https://orcid.org/0009-0003-8023-3380}}
}
\date{}
\AfterEndEnvironment{abstract}{%
    \par\smallskip
    {\small\noindent\textbf{Keywords.} Demand strip packing, peak demand minimisation, approximation algorithms.\par
    \smallskip\noindent\textbf{Classification.} Theory of computation: approximation algorithms and scheduling algorithms.\par
    \smallskip\noindent\textbf{Funding.} Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) -- Project number 453769249.\par}%
}

\begin{document}
\maketitle
\begin{abstract}
  In Demand Strip Packing, jobs run without interruption before a common deadline.
  The objective is to minimise the maximum simultaneous demand. For $k=1/\eps\ge1$,
  we give a deterministic $(3/2+\eps)$-approximation using
  $O(n\log(n+2))+2^{O(k\log^2(2k))}$ arithmetic operations and comparisons.
  The bound holds for arbitrary processing times. Our starting point is the arrangement
  of jobs whose demand exceeds half the optimum. These jobs are disjoint in an optimal
  schedule, but even a very short interval may contain arbitrarily many of them.
  We show how to assign whole groups of jobs to a bounded number of ordered runs
  or to short exceptional intervals. When two gaps each occupy almost half the
  horizon, the total processing time of the tall jobs determines how finely we
  need to group them. The search uses only the reduced job lists. We expand the
  groups and insert the omitted jobs once, after finding a successful placement.
\end{abstract}

\section{Introduction}

Suppose that a collection of appliances must finish their work by a common deadline.
Each appliance draws a fixed amount of power while it runs, and its operation cannot
be interrupted. How much supply capacity is needed if we may choose when to start
each appliance? In \emph{Demand Strip Packing}, the input consists of a deadline
$D>0$ and $n$ jobs. Job $j$ has a processing time $p_j\in(0,D]$ and a demand $h_j>0$.
A schedule assigns each job a start $s_j\in[0,D-p_j]$. Its peak is
\[
  \max_{0\le t<D}\ \sum_{j:\,s_j\le t<s_j+p_j} h_j .
\]
We write $\OPT$ for the least attainable peak. We also call $p_j$ the width and
$h_j$ the height of job $j$. A packing of the corresponding rectangles in a strip
of width $D$ gives a schedule by taking their horizontal coordinates. The scheduling
problem only requires that the sum of the active heights respect the peak bound.

Even for square jobs, achieving a fixed ratio below $3/2$ in polynomial time would
imply $\mathrm{P}=\mathrm{NP}$~\cite[Theorem~15]{galvez}. Eberle, Hommelsheim, Rau and
Walzer~\cite{ehrw} attained a ratio of $3/2+\eps$ for every fixed $\eps>0$.
Their result raises the question of how the running time depends on $1/\eps$ as
the ratio approaches $3/2$. We obtain a bound in which the exponent is linear
in $1/\eps$ up to logarithmic factors.

\begin{theorem}\label{thm:main}
  For $0<\eps\le1$ and $k=1/\eps$, there is a deterministic
  $(3/2+\eps)$-approximation algorithm for Demand Strip Packing using
  \[
    O(n\log(n+2))+2^{O(k\log^2(2k))}
  \]
  arithmetic operations and comparisons. There is no restriction on the number
  or sizes of the distinct processing times. For rational input of binary length
  $L_{\mathrm{in}}$, the bit complexity is $2^{O(k\log^2(2k))}\poly(L_{\mathrm{in}})$.
\end{theorem}

For $\eps>1$ we can use accuracy one. The additive bound allows us to
sort the input once and to run an exponential search on data of size
depending only on $k$. Scanning all jobs in every branch of that search
would be too expensive.

\subsection{How the algorithm uses tall jobs}

Suppose first that we know $\OPT$. Two jobs of demand greater than $\OPT/2$
cannot run at the same time in an optimal schedule. We call these jobs
\emph{tall} and a maximal interval without a tall job a \emph{gap}.
If the tall jobs run consecutively from time zero in nonincreasing order
of demand, the input determines their entire load profile. This is the
starting point of the neat schedules of Eberle et al.~\cite{ehrw}.

We allow several \emph{runs}, each consisting of jobs placed back-to-back
in increasing or decreasing order of demand, with ties allowed. After
rounding demands, a run is determined by its start, its direction and
the total processing time at each demand level. Finding these totals is
the difficulty. Even a very short run can contain arbitrarily many jobs
with distinct processing times.

We group jobs of equal rounded demand before choosing their positions and
assign each group as a whole. To see why the size of a group matters,
consider two gaps that each occupy nearly half the horizon. We would like
to collect the tall jobs in two runs, one at each end. Moving a whole
group to the left can lengthen the left run. If the interval between
the gaps is wide enough, we can shift the other jobs to accommodate
this change. If it is very short, we make room for a third run. Its
length is bounded by the tall processing time between the gaps plus
the lengths of at most two groups per rounded demand. The total processing
time of all tall jobs tells us how small to make the groups. We need
neither the gap positions nor the identities of the jobs between them.

Other gap patterns allow us to reserve an interval for jobs left over
after grouping. For instance, we can sometimes sort the high-demand jobs
everywhere except in a few short windows. A job that crosses a window
boundary need not fit entirely on either side of it. Guessing which jobs
cross two boundaries could require trying all pairs of input jobs.
We show that the short crossing jobs can stay in the common supply of
jobs. The reserved interval covers the loss in assigning that supply,
and only a bounded number of long jobs remain as candidates for each
crossing.

Once the algorithm has assigned jobs to runs or windows, it must place
them in time and fit the remaining jobs around them. We reduce this task
to choosing $O(k\log(2k))$ times. A tree of tight constraints determines
their coordinates, and a dynamic program records the load at each one.
Both steps have only $\poly(k)$ choices per coordinate. This gives
the exponent in \cref{thm:main}. The constants in the proof are large
and serve to make the different rounding bounds compatible.

\subsection{Related work}\label{sec:related}

Steinberg's rectangle-packing criterion gives a $2$-approximation for Demand
Strip Packing~\cite{steinberg,galvez}. Gálvez, Grandoni, Jabal Ameli and
Khodamoradi~\cite{galvez} and Deppert, Jansen, Khan, Rau and Tutas~\cite{deppert}
independently obtained a ratio of $5/3+\eps$. Deppert et al.\ also give a schedule
of peak at most $(1+\eps)\OPT+\max_j h_j$~\cite[Theorem~1]{deppert}. This bound
is particularly useful when the largest demand is small compared with $\OPT$.
For integral processing times, Jansen, Rau and Tutas~\cite[Theorem~5]{jrt}
attain $5/4+\eps$ in pseudopolynomial time. Their running time depends on
the numerical value of the deadline.

The closest result to ours is the $(3/2+\eps)$-approximation of
Eberle et al.~\cite{ehrw}. Their algorithm distinguishes two kinds
of schedules. A schedule is \emph{$(\delta,H)$-neat} if its peak is at most $(3/2+\delta)H$
and the jobs of demand greater than $H/2$ run consecutively from zero in
nonincreasing order of demand. Eberle et al.~\cite[Theorem~1.2]{ehrw} show
that every instance admits a $(\delta,\OPT)$-neat schedule or a
\emph{forgiving} schedule. The latter accommodates an extra job of demand
$\OPT$ and duration $\lambda D$ at peak at most $3\OPT/2$, for
$0<\lambda\le\min\{\delta/(3(5+4\delta)),1/60\}$.
Their search for the neat schedule has parameter term
$2^{O(k^5\log(2k))}$~\cite[Lemma~10.3]{ehrw}. In the forgiving case,
their Algorithm~15 invokes the partial-packing algorithm of
Deppert et al.~\cite[Theorem~19]{deppert} with accuracy proportional to
$\eps$. The enumeration of capacity profiles in this step accounts for
the doubly exponential term in \cref{tab:related-work}.

\begin{table}[!htb]
  \captionabove{Parameter terms for the ratio $3/2+\eps$, with $k=1/\eps$ and
    $L=\log_2(2k)$. The table omits work on the original job lists. The neat
    column assumes the existence of a suitable neat schedule.}
  \label{tab:related-work}
  \centering\small
  \renewcommand{\arraystretch}{1.25}
  \begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
    \toprule
    \textbf{Algorithm} & \textbf{Neat schedules} & \textbf{All instances} \\
    \midrule
    Eberle et al.~\cite{ehrw} & $2^{O(k^5 L)}$ & $2^{2^{O(k L)}}$ \\
    \textbf{This paper} (\cref{thm:main}) & $2^{O(k L^2)}$ & $2^{O(k L^2)}$ \\
    \bottomrule
  \end{tabular*}
\end{table}

To obtain the same running time for all instances as for neat schedules,
we use more information about the gaps between tall jobs. When a gap
gives us a spare interval of constant relative width, the partial-packing
test in \cref{sec:dummy} suffices. If the guaranteed width is only
$\Theta(\eps)$, the dependence of that test on the width would exceed
our time bound. In this case we use the positions of the gaps in the
existence proof to show how the jobs can be arranged in sorted runs
and short windows. The algorithm can find such an arrangement without
knowing the gap positions.

In the online setting studied by Bruchhold et al.~\cite{online-dsp},
each start must be fixed irrevocably before the next job is revealed.
Their asymptotic ratio of $3/2+\eps$ allows an additive term proportional to
the largest demand~\cite[Theorem~23]{online-dsp-full}. We assume that the
full instance is given in advance and obtain an absolute approximation guarantee.

\section{From a trial height to a finite search}\label{sec:trials}

We replace the unknown optimum by a short list of trial heights $H$.
Each trial seeks a schedule of peak at most $PH$, where $P=3/2+\eps/2$.

Write $A=\sum_j p_jh_j$ and $b_0=\max\{\max_j h_j,A/D\}$.
For nonempty input, $b_0\le\OPT\le2b_0$. The upper bound follows from
Steinberg's rectangle criterion~\cite{steinberg} in a strip of dimensions
$D\times 2b_0$. The empty input needs no search.

Test $H=b_0(1+i/m)$ in increasing order for $0\le i\le m=\lceil16/\eps\rceil$.
The first height at least $\OPT$ satisfies $H\le\OPT+b_0/m\le(1+\eps/16)\OPT$.
We call this the \emph{completeness trial}. Success by this trial suffices
because $P(1+\eps/16)\le3/2+\eps$.

Within a trial we divide durations by $D$ and demands by $H$, keeping
the notation $p_j,h_j$. The horizon is $[0,1)$, the area is at most one
and $b=b_0/H\in[1/2,1]$. In the completeness trial an optimal schedule
has normalised peak at most one. We call it the \emph{source schedule}
and use it only to prove existence. An earlier trial may return any
verified solution of normalised peak at most $P$.

In these units a job is \emph{tall} if $h_j>1/2$,
\emph{medium} if $2/5<h_j\le1/2$ and \emph{low} otherwise. We call
the tall and medium jobs together \emph{high}. The algorithm knows these
sets because it uses the trial height $H$ in place of $\OPT$. It rejects
a trial if the total tall duration exceeds one. In a source of peak at
most one, the tall jobs are disjoint, and the other jobs have combined
demand at most $1/2$ wherever a tall job runs. Gaps may touch either
end of the horizon. Reflecting an interval $[s,e)$ to $[1-e,1-s)$
preserves the peak when applied to the entire schedule. We may check
pointwise bounds on the open cells between successive endpoints because
the load of half-open intervals is right-continuous.

Two of the structural results we use require the optimum to equal one.
In the completeness trial we can ensure this by adding a job of duration
one and demand $1-\OPT/H$, omitting it if its demand is zero. It raises
the load everywhere by the same amount. Its demand is at most $\eps/16$,
so the tall jobs and their gaps stay unchanged. We delete this auxiliary
job after applying the result. It appears only in the existence proof.

The first applicable row of \cref{tab:cases} tells us which search is
guaranteed to succeed. In the first three rows the gaps allow us to reserve
space for jobs left over after rounding. In the last three rows the
tall jobs can be arranged in at most three runs, and a sweep inserts
the omitted jobs around them. The algorithm tries the searches at each
height until one succeeds. It never has to identify the applicable row.

Here $c_0$ is an absolute constant and $0<v<u<c_0$ with $u,v=\Theta(\eps)$.
A \emph{long} gap has length greater than $1/2-3c_0$. At most two such
gaps fit. We specify the scales in \cref{sec:scales}.

\begin{table}[!htb]
  \captionabove{The gap patterns in a source of peak at most one. A spare
    interval of width $g$ accommodates an extra job of duration $g$ and demand one.}
  \label{tab:cases}
  \centering\small
  \renewcommand{\arraystretch}{1.2}
  \setlength{\tabcolsep}{4pt}
  \begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.39\linewidth}
      >{\raggedright\arraybackslash}Xl@{}}
    \toprule
    \textbf{Condition on gaps}                               & \textbf{Structure used by the search} & \textbf{Reference}       \\
    \midrule
    A length in $[c_0,1/2-3c_0]$                             & Spare width $c_0/2$                   & \cref{thm:dummy}         \\
    A length in $[v,c_0]$                                    & Short exceptional windows             & \cref{lem:local}         \\
    Gaps shorter than $v$ have total length greater than $u$ & Sorted runs and spare width $v$       & \cref{lem:runspare}      \\
    No long gap                                              & One decreasing tall run               & \cite[Lemma~4.1]{ehrw}   \\
    One long gap                                             & Up to two tall runs                   & \cref{lem:one-long-gap}  \\
    Two long gaps                                            & Up to three tall runs                 & \cref{lem:two-long-gaps} \\
    \bottomrule
  \end{tabularx}
\end{table}

The first row uses a separate test, given in \cref{sec:dummy}. For the
other rows we develop a common search below and apply it to runs and
windows in \cref{sec:assign}. We then construct the required schedules
from the source in \cref{sec:scales,sec:long}.

To specify a run, round demands up to multiples of
$\eta=1/\lceil1000/\eps\rceil$ unless another mesh is stated.
Split the run at the medium--tall boundary if necessary. Its rounded
profile now has $O(k)$ constant levels. We store the exact duration at
each level. In particular, rounding the height of a job never requires
rounding its processing time.

We reduce the number of choices for these durations by grouping jobs
of the same \emph{type}, which specifies their rounded demand and any
category or label required by the search. For a cap $q>0$ keep jobs
longer than $q$ separately. In each type take the other jobs in a fixed
order and close a group just before the next job would take its total
duration above $q$. Call each such group a \emph{bundle}. Two consecutive
bundles of one type have combined duration greater than $q$. Pairing
consecutive bundles leaves at most one unpaired bundle per type.
Thus $m$ types of total duration $S$ give at most $m+2S/q$ bundles
and separately kept jobs together, regardless of the shortest duration.
Each application must show how to assign the predetermined bundles
even when their members come from different parts of the source.

The search uses records consisting of a type, an exact duration and a
flag distinguishing bundles from individual jobs. Equal records are
interchangeable, so we can store their multiplicities. We keep the list
of members of each bundle separately for reconstruction. Throughout the
algorithm we reject choices that exceed the stated bounds on the numbers
of records, intervals or runs.

A bundle runs its members consecutively and sums their durations.
For jobs of small demand we can also start several jobs together.
Their representative has the sum of their demands and the longest
of their durations. The proof first limits the number of starts in
a witness and then constructs the representatives from the input
without knowing those starts.

\begin{lemma}[Compression of jobs of bounded total demand]\label[lemma]{lem:compression}
  Suppose a designated family has total demand at most $U'$ and $a>0$.
  It can be replaced by at most $\lceil U'/v\rceil$ jobs, where
  $B_0=2\lceil U'/a\rceil+2$ and $v=a/(4(B_0+1))$.
  Each replacement job has demand at least $v$. Some jobs of total
  demand at most $a/2$ are saved for later. With any fixed background,
  a source for the family yields a schedule for its replacements with
  peak increase at most $2a$. Expansion of a replacement at its start
  does not increase load.
\end{lemma}
\begin{proof}
  In the source keep demands above $a$ at their starts. Group the rest
  in start order, closing on reaching demand $a$. Move each group to
  its earliest start. Only one group can straddle a given time in start
  order, so the load increase is at most $2a$. There are at most $B_0$
  distinct starts for the family.

  For the input reduction, keep demands above $v$ individually.
  Sort jobs of demand at most $v$ by nonincreasing duration.
  Save the fewest leading jobs reaching demand $2B_0v$, or the entire
  list if it falls short. Group the rest consecutively, closing on reaching
  $v$, and save an incomplete final group. The saved demand is at most
  $(2B_0+2)v=a/2$. Represent each complete group by its total demand and
  maximum duration.

  To prove feasibility, assign these groups to the source starts in
  nonincreasing representative duration. At duration $p$ each start
  supplies the demand of jobs of height at most $v$ there of duration
  at least $p$, less the demand of groups already assigned there.
  The supplies are nonnegative by induction. Their sum is at least
  $2B_0v$ by the saved initial list and the preceding groups, so one
  start supplies at least $2v$. Assign the next group there. At each
  start and each duration threshold, the assigned demand above that
  threshold never exceeds the original supply. Applying this comparison
  at the elapsed time since the start proves pointwise domination.
  The members of a group can all run at its start on expansion.
\end{proof}

We can now separate the two kinds of decisions in the search.
First we determine a short list of possible start times. Then we assign
the representatives to these times, keeping track of the load.
An interval specified in advance may stand for a single job, a whole
level in a sorted run or space reserved for several jobs. Its position
can remain free. This will allow us to use a run whose location in the
proof depends on a gap the algorithm cannot see.

\begin{lemma}[Finite search]\label[lemma]{lem:finite}
  Suppose we have $O(k\log(2k))$ specified intervals with known
  durations and demands. They may form runs with prescribed adjacencies,
  have fixed endpoints, or be required to lie in a constant number
  of windows of prescribed maximum lengths. We can also require
  specified intervals to be outside those windows or prescribe a
  weak order of their endpoints relative to the windows. Any
  crossing may collapse to a contact. In addition we have low jobs of total demand
  $U'=O(\log(2k))$.
  If there is a placement of peak at most $3/2+10\eta$, a schedule of
  peak at most $P$ can be found within the bound of \cref{thm:main}.
  Only the low jobs may be regrouped. The window restrictions here
  apply to the specified intervals.
\end{lemma}
\begin{proof}
  Use \cref{lem:compression} with $a=\eta$. There are
  $\poly(k)$ representatives using $O(k\log(2k))$ distinct starts
  in the witness. Round their demands up to multiples of $\eta v$,
  increasing each by a factor at most $1+\eta$. The witness peak
  is below $3/2+20\eta$. Make nodes for zero, one, all specified
  endpoints, the window boundaries and the distinct low starts.
  Enumerate their weak order and the incident labels of specified
  intervals. Impose chronological order, fixed differences, ties,
  and any window constraints. Include $x_{\mathrm{end}}-x_{\mathrm{zero}}=1$.
  Write every equality, including a tie, as two opposite difference
  constraints. For every low representative, add in the witness an
  arc from its start to the first node at or after its end with lower
  bound its duration. This last choice is not enumerated per job.

  To see why so few coordinates suffice, write each constraint as
  $x_j\ge x_i+w$. With zero as root
  every node is reachable, and no positive cycle is possible in the
  witness. The longest path distances give feasible coordinates,
  including the anchored endpoints. Each coordinate has a tight
  path from zero. There is therefore a rooted tree of tight arcs,
  obtained for example by breadth first search on the tight arcs.
  Enumerate trees with each arc weight from the polynomial list of
  possible bounds, including representative durations. This gives
  $2^{O(k\log^2(2k))}$ possibilities. Check the known constraints.
  The witness tree preserves an upper bound on the load on each
  surviving cell, since a low job stops by the designated node and
  all other intervals respect endpoint order. At a merged node use
  the last old node in that merged class for the comparison. Between
  nodes the low load can only fall.

  For each choice check the specified load alone against the cap
  $3/2+20\eta$ at every node, also when the low family is empty.
  Then process the representatives in a fixed order.
  The state stores their total rounded loads at all distinct nodes
  other than the terminal node at time one, in units of $\eta v$. Each transition chooses a
  start among the listed low starts with start plus exact duration
  at most one.
  Reject if the combined load at any node exceeds $3/2+20\eta$.
  This suffices since there are no starts between nodes. The state
  count is $\poly(k)^{O(k\log(2k))}$. Recover a successful path, expand
  at the chosen starts and put the saved jobs at zero.
  This adds at most $\eta/2$. When the specified intervals are
  reservations, their later replacement by jobs with pointwise
  dominated load also preserves the bound.
\end{proof}

\section{Assigning jobs to runs and windows}\label{sec:assign}

To apply \cref{lem:finite}, we need to bound both the number of specified
intervals and the total demand of the low jobs. A bound on area alone
gives neither, as the jobs may be arbitrarily short. We first treat the
last three rows of \cref{tab:cases}, where only the tall jobs have to
form runs. We then turn to the two searches that use a small spare
interval.

Suppose that the tall runs have been placed. We want to omit enough
short jobs to make the search small and then insert them by sweeping
from left to right. A tall run of increasing demand creates a difficulty.
A job that fits at its start may encounter a higher load before it
finishes. We adapt the squeezing argument of Eberle et al.~\cite{ehrw}
by reserving capacity for all upward jumps during the job. The sum of
these jumps over the horizon is the \emph{positive variation} of the
tall load, counting its initial value as a jump from zero.

\begin{lemma}[Adaptive omission and insertion]\label[lemma]{lem:adaptive-sweep}
  In a normalised trial suppose the area of all jobs is at most one.
  Fix a tall schedule whose load $T$ has total positive variation at most
  ten. All other jobs have demand at most $1/2$, and the low ones have
  demand at most $2/5$. Let $0<\eps\le1$, $P=3/2+\eps/2$ and
  $0<y_0\le\eps/100$.
  One can compute a cutoff $y\ge y_0$ such that the low jobs of duration
  greater than $y$ have total demand $O(\log(2/y_0))$.
  Given a schedule of peak at most $P$ of the fixed tall jobs and
  the retained non-tall jobs, one can insert the omitted jobs at the
  same peak in polynomial time. Here the omitted jobs are the low jobs
  of duration at most $y$ and the other non-tall jobs of duration at
  most $y_0$. All non-tall jobs may move.
\end{lemma}
\begin{proof}
  Put $F(t)=\sum_{j\,\mathrm{low},\,p_j\le t}p_jh_j$ and
  $C=22000$. Consider the scales $y_0,2y_0,4y_0,\ldots$ through the
  first one at least one. Choose the largest scale $y$ with
  $F(y)\ge Cy$, or set $y=y_0$ if none exists. Every subsequent scale
  $2z$ satisfies $F(2z)<2Cz$, so the low jobs of lengths in $(z,2z]$
  have total demand less than $2C$. Thus the retained low demand is at
  most $2C\lceil\log_2(1/y_0)\rceil$.

  If $y>y_0$, first insert the omitted low jobs as follows.
  Fix $K=32$. In a preparatory scan seek the earliest time $t$ at or
  after the cursor with load at most one. The cursor starts at zero.
  If there is no such $t$, stop the scan. Let $s$ be the next non-tall
  start strictly after $t$, or one if there is none.
  \begin{enumerate}
    \item If $s-t\ge Ky$, mark $[t,s)$ and continue from $s$.
    \item If $s-t<Ky$ and the load throughout $[t,s)$ is at most one,
          move one job starting at $s$ to $t$ and continue from $t$.
          If $s=1$, leave this final interval unmarked and stop.
    \item Otherwise let $r$ be the first time in $(t,s)$ with load
          strictly greater than one. Skip $[t,r)$ and resume at $r$.
  \end{enumerate}
  The move in the second case preserves the peak, since the job adds
  at most $1/2$ only before its old start. Each moved start stays at
  or behind the cursor. In the third case the rise at $r$ is due to a
  jump of $T$. Since no non-tall job starts in $(t,r]$, the load deficit
  below one at any point in $[t,r)$ is bounded by the sum of all
  positive jumps of $T$ in $(t,r]$. These charged intervals are
  disjoint and the final unmarked tail has length at most $Ky$.
  Thus the total integrated deficit below one outside the marked
  intervals is at most $E=11Ky$. A subsequent move cannot change the
  load behind the cursor. The scan terminates in polynomial time,
  since each non-tall job moves at most once, each skipped rise is
  distinct, and the marked intervals end at distinct non-tall starts
  or at the deadline.

  Write $W$ for the sum of the lengths of the marked intervals and $m$
  for their number. We have $W\ge F(y)-E$, since the area before
  insertion is at most $1-F(y)$ but is at least $1-W-E$ outside
  the marked intervals. Also $my\le W/K$.
  Each marked interval $[t,s)$ is still free of non-tall starts in
  its interior. Write $v_d(z)$ for the sum of the positive jumps of
  $T$ in $(z,z+d]$. Its integral over $[0,1-d)$ is at most $10d$,
  because a jump is counted for a set of times of length at most $d$.
  Within each marked interval scan forward for the earliest point
  $z<s-y$ where the current load plus $v_y(z)$ is at most $11/10$.
  Start the next omitted low job there and continue. Its demand is at
  most $2/5$ and the only new non-tall starts lie at or behind the
  cursor. Hence the load before insertion throughout its interval is
  at most $11/10$, and the peak stays at most $P$.
  Failure would imply area at least
  \[
    1-W-E+\tfrac{11}{10}(W-my)-10y
    \ \ge\ 1+(\tfrac1{10}-\tfrac{11}{10K})W-E-10y>1,
  \]
  where the last inequality uses $W\ge(C-11K)y$.

  In all cases the jobs still to insert have duration at most $y_0$
  and demand at most $1/2$. Now release all non-tall jobs.
  Use $v_{y_0}$ as defined above, also when the first scan was unnecessary.
  Scan from zero for the first $z<1-y_0$ where the current load plus
  $v_{y_0}(z)$ is at most $P-1/2$. If a non-tall job starts in
  $(z,z+y_0)$, move one having the earliest such start to $z$.
  Otherwise put the next omitted job at $z$. In either case the
  load increases only before the next old non-tall start and for at
  most $y_0$ time units, so the peak stays at most $P$. The cursor
  never moves back, and each non-tall job is moved or inserted at most
  once in this scan. Failure would imply area strictly above
  \[
    (1+\eps/2)(1-y_0)-10y_0\ge1,
  \]
  a contradiction. All searches are over step functions with only
  polynomially many events.
\end{proof}

We apply \cref{lem:adaptive-sweep} with $y_0=\eps/1000$. Suppose we
are given the jobs in each of at most three disjoint monotone tall runs.
The positions of the runs may still be unknown. We enumerate their order
and require each run to end before or at the start of the next. For each
rounded level of a run we specify one interval of the exact total duration
of the jobs assigned to that level. We also specify each medium job longer
than $y_0$ individually. There are at most $3/y_0$ such jobs by the area
bound. The retained low jobs have total demand $O(\log(2k))$. Thus these
intervals and jobs meet the size bounds of \cref{lem:finite}.

When expanding a level we sort \emph{all} its member jobs together by
actual demand in the direction of the run. Bundles determine the assignment
to a run, but their members need no longer stay together within a level.
This preserves the rounded profile and gives an actual tall load of positive
variation at most three. We can therefore insert the omitted jobs by
\cref{lem:adaptive-sweep}. It remains to find suitable assignments to
the tall runs. We do this in \cref{sec:long}.

We next consider the second and third rows of \cref{tab:cases}. Here
we arrange both tall and medium jobs, and the retained low jobs have
total demand $O(1)$. A \emph{spare interval} of width $g=\Omega(\eps)$
means that the witness accommodates an extra job of demand one and
duration $g$. In the search we give this dummy job the known demand
$b=b_0/H$. Since every original demand is at most $b\le1$, we can
replace the dummy by any list of jobs of total duration at most $g$,
running them consecutively. If we know only a lower bound on the width,
we may shorten the dummy accordingly.

First suppose that all high jobs form sorted runs. We can allow a small
error in the time assigned to each level. We trim each run in order of decreasing
demand and put the removed jobs in the spare interval. Keeping the
high end of each run fixed then ensures that its rounded load never
exceeds the old rounded load.

\begin{lemma}[Sorted runs with a spare interval]\label[lemma]{lem:runspare}
  Suppose all retained high jobs form at most $R=O(1)$ monotone
  runs and there is a spare interval, with combined peak at most
  $3/2$ in trial units. Runs may overlap. The placement can
  be recovered at peak at most $P$ within the claimed time, keeping
  at most $R+1$ runs of high jobs, up to splitting by category.
\end{lemma}
\begin{proof}
  Round high demands up on the $\eta$ grid, separating medium and
  tall even at equal rounded height. Assume runs have been split
  accordingly. There are $m=O(k)$ types. The peak increase is at most
  $4\eta$ since the source has at most four high jobs simultaneously
  in trial units. Use positive upper bounds $R,m$ even for empty
  lists, and enumerate run categories and orientations. Put
  $z=g/(100R)$, $v=z/(10m)$.
  Enumerate the run of every job longer than $z$, at most $3/z$
  jobs. For the other jobs of duration greater than $v$, of which
  there are at most $N=\lceil3/v\rceil$, use a dynamic program.
  For each type and run store the sum of durations individually
  rounded down to multiples of $v/N$. Keep one assignment per vector,
  trying all compatible runs for each successive job.
  There are $\poly(k)^{O(k)}$ states. The vector of the witness yields
  a representative with error at most $v$ per entry.

  Bundle jobs of duration at most $v$ within each type at cap $v$.
  There are $O(m+1/v)=O(k^2)$ bundles. Guess the total duration
  of these jobs in each type and run in the witness, rounded down
  to a multiple of $v$. Fill these targets in turn with whole bundles,
  stopping before the next bundle would exceed the target. For each
  type the targets sum to at most its supply, even when a bundle
  mixes jobs from several witness runs. Rounding and the unused part
  of the target together lose at most $2v$ per entry. Treat bundles
  as single jobs for the following trimming step.
  In each run read levels from higher to lower demand. The excess
  of any cumulative width over the witness is at most $mv$.
  Remove the first jobs of duration at most $z$ in this order until
  at least $mv$ has been removed or none remain. Every cumulative
  width now fits the witness, since a prefix from which all such jobs
  have gone contains only exactly guessed jobs. Removed duration per
  run is at most $mv+z$. Thus the total set aside is at most
  $2Rmv+R(mv+z)<g$.

  Anchor each run at its high-demand end in the witness. The new
  rounded profile is pointwise dominated by the old rounded profile.
  Use \cref{lem:finite}, including the dummy. Replace the dummy by
  all set-aside jobs sorted by decreasing demand. Within each rounded
  level expand in monotone order. This proves the claim.
\end{proof}

The same idea works when the high jobs are sorted only outside a few
short windows. We may then have jobs that cross window boundaries and
cannot be put into a group on either side. The next lemma shows how to
choose the long crossing jobs from a short list and account for the short
ones by their total duration. We call the groups outside the windows
\emph{ordinary groups}.

\begin{lemma}[Short exceptional windows]\label[lemma]{lem:local}
  Let the retained low demand be at most a known $V=O(1)$ and
  let $g=\Omega(\eps)$ be the width of a spare interval.
  Suppose a witness has at most $s=O(1)$ disjoint windows of total
  length at most $Cg$ for an absolute constant $C\ge1$.
  There are at most $I=O(1)$ individual intervals, including the
  dummy and every high job crossing a window boundary. Every other
  high job is either contained in a window or belongs to one of at
  most $R=O(1)$ consecutive groups outside the windows. Each group
  has one category and one demand after rounding up on the $.001$
  grid in trial units. Suppose that with these roundings,
  the retained low jobs and the dummy of trial demand $b$ the peak
  is at most $3/2$ in trial units.
  A schedule of peak at most $P$ can be recovered in the claimed time.
  In the output, outside windows of total length at most $sCg$,
  the high load is due to at most $R+I$ monotone runs, counting
  individual jobs as singletons and the dummy replacement as one run.
\end{lemma}
\begin{proof}
  We use the spare interval to cover three losses. We may leave short
  jobs out of individual positions, leave a little space unused in each
  ordinary group and round down the time reserved inside the windows.
  We bound their combined duration by $g$. Throughout the proof, a
  \emph{window job} means a high job contained in a window that has
  no individual position.

  Set
  \[
    D_0=100(R+1),\qquad z=g/D_0,\qquad
    \theta=\min\{z,g/(100(I+1))\}.
  \]
  Here $z$ is the precision for the widths of ordinary groups and
  $\theta$ is the cutoff for individual positions. In the witness remove
  every individual high job with $p_j\le\theta$, keeping the dummy.
  The total duration $E$ removed is at most $I\theta\le g/100$.
  These jobs remain in the supply available to the algorithm. We will
  account for them by total duration, so we need never identify them.

  Inside the windows we want to specify the longer jobs individually
  and reserve intervals for the shorter ones. We separate them by a band
  $(\mu,w]$ of small total duration. The reason for leaving a band
  between the two lengths is that there will be $O(g/w)$ reservations,
  each losing $O(\mu)$ time. We can make this loss a small fraction
  of $g$ by choosing $\mu/w$ sufficiently small.

  More precisely, put $a_0=\eta g/D_0$ and
  \[
    K'=\lceil 10^4(1+C+R+s+I+V)\rceil,\quad
    r=\lceil1000(C+1)\rceil,\quad G=2000K'.
  \]
  Consider the $r$ bands $(a_0G^{-i-1},a_0G^{-i}]$ for $0\le i<r$.
  At most four high jobs overlap at any point in the witness. The
  total duration of window jobs over all bands is therefore at most
  $4Cg$. In some band $(\mu,w]$ it is at most $g/100$. We set aside
  the window jobs of this band for the dummy.

  The algorithm tries each band. For a fixed band it first groups
  \emph{all} high jobs into bundles of cap
  $\beta=\min\{\mu,\theta\}$. A refined type specifies the category,
  the demand rounded up on the $.001$ grid and the demand rounded up
  on the finer $\eta$ grid. There are at most $2000/\eta$ refined types.
  Since the total high duration is at most three, this gives
  $O(1/\beta+1/\eta)=O(k^2)$ records. Jobs longer than the cap
  have separate records. This grouping is done once per band, before
  choosing any individual jobs.

  We now guess the numbers of windows, ordinary groups and surviving
  individual intervals, and the category and coarse demand of each
  ordinary group. For the individual high jobs we choose among at most
  $3/\theta=O(k)$ records of jobs longer than $\theta$. For window
  jobs in the band or longer than $w$ we guess the multiplicity of
  each record used. The sum of the latter multiplicities is at most
  $4Cg/\mu=O(k)$, with at most $3/\mu=\poly(k)$ candidates globally.
  Thus we can enumerate these multisets as lists of bounded length.
  We keep the window jobs longer than $w$ explicit. We round surviving
  individual high jobs and window jobs up to multiples of $\eta$, adding
  at most $4\eta$ to the peak. Ordinary groups keep their coarse demands
  and the dummy keeps its trial demand $b$.

  It remains to reserve time for the window jobs of duration at most
  $\mu$. We call each reserved interval a \emph{slot}. It contains
  parallel lanes, each for jobs of one refined type, and its demand
  is the sum of the lane demands. We first prove that a short list
  of slots suffices.

  Apply \cref{lem:compression} to the low jobs with $a=\eta$,
  grouping starts and rounding demands as in \cref{lem:finite}.
  To divide the windows into few cells, we also need to bound the number
  of distinct low \emph{ends}. In the reduced witness round up the ends of jobs of
  rounded demand at most $\eta$ in decreasing endpoint order, taking
  consecutive groups of demand first reaching $\eta$ (the last may
  be smaller). Use the latest end of each group. This extends the
  intervals, adding at most $2\eta$ load at any time because at most
  one group straddles that time. Jobs of larger demand keep their ends.
  There are at most $2V/\eta+4$ distinct low starts. The rounded
  low demand is at most $(1+\eta)V$, so the number of large ends
  plus the number of new end groups is at most $4V/\eta+1$.
  The peak, including the reservations, is at most
  \[
    (3/2+4\eta+2\eta)(1+\eta)+2\eta\le 3/2+10\eta .
  \]
  The extensions are needed only in this existence argument.

  Partition the windows at these endpoints and all explicit high
  endpoints. There are at most
  $s+8Cg/w+2I+2R+6V/\eta+5$ cells, since at most $4Cg/w$
  window jobs remain explicit. On each cell the capacity left under
  $3/2+20\eta$ is constant. A configuration is a multiset of refined
  types whose demands fit in this capacity. Each copy of a type gives
  one lane.
  Each configuration contains at most five jobs by the minimum high
  demand. The original short intervals, cut at every change, give
  nonnegative lengths of configurations adding to each cell width
  and providing each type's exact total duration (with multiplicity).
  There is one equality per cell and one per type, hence at most
  $K'g/w$ in total, using $g/w\ge1/\eta$. In particular the
  coefficient $K'$ was fixed independently of the band ratio $G$.
  By eliminating linearly dependent positive
  columns we can assume at most $K'g/w$ positive lengths. Indeed one
  can move along a dependence until a coefficient vanishes, keeping
  all lengths nonnegative. Include the empty configuration as needed.

  Round each positive length down to a multiple of $\mu$. Omit
  zero lengths, counting the loss also for these configurations.
  Place the configurations in
  sequence in their cells. Represent each by one specified interval
  of the rounded length and the sum of its lane demands. Unused
  space may be left blank. This gives at most $K'g/w=O(k)$ slots,
  each with at most five lanes. Since lengths are at most $Cg$,
  there are only $\poly(k)$ choices per slot for its length and
  configuration. Enumerate these lists. No cell boundaries need to
  be guessed. For the witness, the shortened slots together with the
  reduced low jobs at their actual ends meet the post-reduction cap
  of \cref{lem:finite}.

  We can now fill the slots and ordinary groups from the same supply.
  All jobs chosen for individual positions or selected as window jobs
  longer than $\mu$ had separate records. A bundle, on the other hand,
  may mix jobs from a window, an ordinary group and a position that
  we temporarily left vacant. We always take a bundle whole and use
  only its labels and duration.

  Guess the ordinary group of every remaining high job longer than
  $z$, at most $3/z=O(k)$ jobs, leaving the known window, band
  and surviving individual jobs out. None of the temporarily removed
  individuals is longer than $z$. For each ordinary group guess the
  total witness duration of its remaining jobs rounded down to
  multiples of $z$. Its specified width is this target plus its
  exactly guessed duration. These guesses have $\poly(k)$ possibilities
  per group.

  First fill each slot lane with still available jobs of
  its refined type of duration at most $\mu$, in a fixed order,
  stopping before the next job would exceed the lane's width.
  Then fill the ordinary targets using all remaining jobs of matching
  constant-grid label and category, of duration at most $z$.
  Stop at each target before exceeding it.

  Why does filling the lanes first leave enough for the ordinary groups?
  In the witness branch each refined type has at least as much supply
  as the sum of its lane widths.
  For each ordinary label the jobs left after the lanes likewise
  suffice for all its targets. This follows by subtraction since
  the lanes use no more than the original window allocation of
  that label. More explicitly, let $Q$ be the sum of the unrounded
  lane lengths for one refined type, and let $q'$ be the total
  duration actually put into its lanes. For $j$ lanes, including
  those rounded to zero, $0\le Q-q'\le 2j\mu$. The first loss is
  less than $\mu$ per lane from rounding, and the second is at most
  $\mu$ per lane from greedy filling. Exhausting the pool cannot
  cause an additional loss since its initial supply was at least
  $Q$. After summing by coarse label, the excess over the ordinary
  witness supply is the sum of these differences plus the omitted
  individual duration of that label. This accounting remains valid even
  if some of the omitted individuals have themselves been used in lanes.
  Each ordinary target loses at most $2z$ by the same reasoning,
  as all eligible objects have length at most $z$.
  Thus the total duration left for the dummy, including the band, is
  at most
  \[
    E+g/100+10(K'g/w)\mu+2Rz
    \ \le\ (2/100+10K'/G+2R/D_0)g<g .
  \]
  Reject any branch exceeding the spare width.

  Use the tree enumeration and load search of \cref{lem:finite}
  \emph{after} the low reduction already made above, with the same
  cap $3/2+20\eta$. Give each window maximum length $Cg$ and keep
  all designated slots and explicit window jobs within them. Use
  the weak endpoint order to keep the ordinary groups outside.
  In the witness the shortened ordinary groups can keep their old
  starts. The low reservations may now be dropped, as reverting to
  the actual durations only decreases load. Thus the already reduced
  instance has the required placement, with no second low reduction.
  Expand low representatives and restore the saved low jobs at zero.
  Expand the slots and the ordinary groups and put unused high jobs in
  the dummy interval in decreasing order. Within an ordinary group
  use decreasing order and leave any unused width at the end.
  The dummy yields just one more run. All choices use
  $2^{O(k\log(2k))}$ possibilities before the finite search.
\end{proof}

\section{Creating a spare interval from short gaps}\label{sec:scales}

We now prove that the structures required by \cref{lem:runspare,lem:local}
actually arise. A gap of intermediate length lets us shift jobs by the
length of the gap and confine the resulting increase in load to a few
short windows. This gives the setting of \cref{lem:local}. If the
uncovered time is spread over many shorter gaps, we collect enough of it
in one region to apply \cref{lem:runspare}.

Both constructions move high jobs within blocks where the low load
changes little. We omit low jobs of duration at most $\gamma$. The
remaining low demand controls how many blocks we need, and each
block can cost us up to $\gamma$ time when we put the omitted jobs
back. This is why we minimise a product in choosing $\gamma$.

Write
$U_H(t)$ for the sum of trial demands of low jobs longer than $t$.
Take $M_0=10^{15}$ and minimise
$2^{-i}(1+2U_H(2^{-i}))$ for $1\le i\le M_0$, writing
$\gamma=2^{-i}$ for the selected duration. Set
\[
  \begin{gathered}
    V=1+2U_H(\gamma),\quad R_0=\lceil10^{10}V\rceil,\quad
    x=\eps/(10R_0),\\ c_0=2^{-M_0}/10^{12},
    \quad u=c_0\eps/1000,\quad v=u/(10^8 R_0).
  \end{gathered}
\]
The sum of all the tested quantities is at most five, since for
each job the sum of dyadic lengths below its duration is less than
twice its duration. Thus $\gamma V\le5/M_0$, $R_0\gamma<.01$,
and $V$ is bounded by an absolute constant. In particular
$x,u,v=\Theta(\eps)$, $10^6v<\min(x,\gamma)$ and
$100u<y_0=\eps/1000$. We call the remaining low jobs the
\emph{low core}. Write $U\le V$ for their total demand and $f$ for
their load in the source schedule. The total variation of $f$ is at most
$2U$, since each job has one start and one end.

We first describe two operations used in both constructions. The first
sorts high jobs wherever enough capacity remains. The second uses that
order to insert the jobs we have omitted. Let the \emph{ordinary region}
consist of $s$ disjoint half-open intervals on which the source load
of the low core and the high jobs is at most $1.01$. The rest of the
horizon is exceptional. Divide the ordinary region into $m\le s+100U$
half-open blocks in each of which $f$ has oscillation at most $0.02$.
To see this, accumulate the absolute jump sizes in time order within
each ordinary interval. At a jump which would make the accumulated sum
greater than $0.02$, open a new block at that jump and reset the sum
to zero. The jumps through and including each cut cost more than $0.02$
disjointly.

Within these blocks we can rearrange the high jobs so that the peak in
the ordinary region is at most $1.47$ and the exceptional region stays
unchanged. We will obtain at most $12m$ pieces on each of which both
the combined high load and the tall load alone are nonincreasing.
The argument also applies if we first omit some medium jobs.

Freeze all high jobs crossing block boundaries. At most two high jobs
run at once in any ordinary block in the source. If a block has no
positive-length intersection of two high jobs, its contained high jobs
can be sorted in nonincreasing height order into a consecutive run after
the frozen initial jobs and before the frozen terminal jobs. The high
jobs remain disjoint. If a single frozen job spans the block, there
is nothing to move in this case. Since each moved job saw a value of $f$ in the
same block, its new load together with $f$ is at most $1.01+0.02$.

If a high pair occurs, then $f\le 0.23$ on the whole block, since the
pair has combined height greater than $0.8$. High jobs of height greater
than $0.62$ are disjoint from every other high job within the block in
the source, since $0.62+0.4>1.01$. First exclude from the working
interval any portions of such jobs frozen at the two ends of the
block. These portions stay fixed. They are a prefix or suffix
(possibly both, one at each end), so the remaining working interval
is connected. No other high job overlaps either excluded portion.
Within the working interval merge all contained high jobs taller
than $0.62$ in a single sorted consecutive
run. For this purpose delete just their time intervals in the projection
onto the high jobs, preserving the order and lengths of every other high
job, then insert their total length at the first deleted position. If
there are no such contained jobs, omit this step. No high job straddles
the place of insertion. Frozen initial and terminal jobs retain their
positions since they lie before all deletions or after all deletions,
respectively. Every high job of height greater than $0.62$, including
an excluded frozen job, still sees a combined load at
most $1.01+0.02$ by the oscillation bound.

The merged run splits the working interval into at most two other
segments. If there is no such run, take the whole working interval
as one segment. On each segment every high job now has height at
most $0.62$. Colour these intervals in two lanes by giving
each job at its start a lane already free, breaking ties arbitrarily.
The source depth bound ensures that a free lane exists. In each lane retain
the positions of frozen jobs and arrange the contained jobs consecutively
in nonincreasing height order between the frozen initial and terminal
jobs. This is feasible because each lane is disjoint. Even if both
lanes now use height $0.62$, the combined load including the core is at
most $2(0.62)+0.23=1.47$. The only upward jumps of the high profile
inside the block can be at the start of the merged run, at the starts
of at most four sorted lane runs, and at the starts of the at most two
frozen terminal jobs. The same list suffices for the tall load since
replacing all heights at most $1/2$ by zero in a sorted lane preserves
its order. There are also at most nine high runs per block before
splitting by category, counting one merged run, at most four lane
runs and at most four boundary jobs, including the excluded jobs.
A job spanning several blocks is counted only once when assembling
the runs. The bound of $12m$ pieces follows, with room to spare.
No low-core start was changed.

The reason for controlling both profiles is that we will first insert
low jobs with all high jobs fixed, and may then insert medium jobs with
only the tall jobs fixed. The same sweep works in both steps. Let the
fixed background be nonincreasing on each of $R$ disjoint
half-open intervals of total length $1-z$. Its behaviour on the
remaining exceptional region is arbitrary. Suppose the current peak
is at most $P$. The movable jobs and all jobs still to insert have
height at most $h$. Put $B=P-h>0$. If all jobs together have area at
most one, and the jobs to insert have duration at most $\delta$ with
$B(1-z-R\delta)\ge1$, they can all be inserted at the same peak.

Indeed, sweep each ordinary piece $[a,b)$ from left to right, looking
for the first time $t$ of total load at most $B$. If some movable job
starts strictly after $t$ but before $b$, move a job with the first
such start $s$ to $t$. The load was nonincreasing on $[t,s)$ and
the new job adds at most $h$ only there. No subsequent piece or
exceptional interval sees an increase. Repeat until either no such
time exists or no movable job starts in $(t,b)$. In the latter case
the load on $[t,b)$ is nonincreasing, so the next omitted job fits at
$t$ if $b-t\ge\delta$. After insertion continue the sweep in the same
piece. Whenever the sweep skips to the next piece without having
finished all insertions, all but a final interval of length at most
$\delta$ in this piece has load strictly greater than $B$. These busy
prefixes remain unchanged later. Thus failure would imply area
strictly greater than $B(1-z-R\delta)$, a contradiction. The cursor is
nondecreasing. Each existing movable job is moved at most once and
each insertion takes place at the cursor. An ordered tree of endpoint
changes with subtree minimum prefix sums and an ordered list of
movable starts implement the sweep in
$O(n\log(n+2))$ operations, as detailed in \cref{sec:finish}.

We apply the test with the original demands in trial units. With $z\le.01$ and at most $R_0$ pieces,
the omitted low jobs can be restored while fixing the high jobs,
since $1.1(1-.01-R_0\gamma)>1$. When there are no exceptional
windows we can subsequently fix only the tall jobs and insert
medium jobs of duration at most $x=\eps/(10R_0)$, since
$(1+\eps/2)(1-R_0x)\ge1$.

\subsection{One gap of intermediate length}\label{sec:intermediate}

Suppose some gap $[l,r)$ has length $q\in[v,c_0]$. We will move the
free time to the right end of the horizon. The shift may create
overlaps elsewhere, so we must also localise the times at which the
new load exceeds $1.01$.

Retain \emph{all} medium jobs. By reflection take $l\ge1-r$,
so in particular $l\ge(1-q)/2$. Delete temporarily every retained
job wholly in the gap. These jobs are medium since $\gamma>q$.
They have total duration at most $2q$, by medium depth two.
Place them consecutively from time zero. Advance every remaining
job starting at or after $l$ by $q$ and leave the other jobs fixed.
The new interval $[1-q,1)$ has load at most $1/2$, because only
jobs starting before $l$ and active just before $l$ can remain
there. Thus it can hold a dummy of demand one.

The peak on $[0,l-q)$ is at most one except on $[0,2q)$, where
the moved medium jobs add at most $1/2$. On $[l-q,l)$ only
advanced jobs originally starting in the gap can add to the
original load. They all covered $r$ in the source, so have total
demand at most $1/2$. If $r=1$ there are none.
For $l\le t<1-q$ compare with the source at $t+q$.
The only additional jobs started before $l$ and ended in
$(t,t+q]$. Their total demand is at most $1/2$ by the tall job
ending at $l$. Moreover the times where this total is greater
than $.01$ are covered by at most 51 intervals of length $q$.
Indeed order the relevant ends with weights their demands and
take the end where each successive multiple of $.01$ is reached.
Any interval of weight greater than $.01$ contains such an end,
so take the length-$q$ window preceding each chosen end.

Merge these windows and the exceptional intervals just identified,
namely $[0,2q)$, $[l-q,l)$ and $[1-q,1)$, clipping to the horizon. There are at most
$60$ windows of total length at most $60q$. The peak outside is
at most $1.01$, so apply the ordinary rearrangement, freezing
every high job crossing a window boundary. Keep these jobs
individual. Round the other ordinary high demands up in trial
units to the $.001$ grid, costing at most $.002$ more outside,
and group consecutive equal levels. There are at most
$12(61+100U)$ runs before splitting, and fewer than $R_0/2$
groups after splitting at all levels and by category.
Use \cref{lem:local} with $q/2<g\le q$ dyadic, $s=60$, $C=120$,
$R=\lfloor R_0/2\rfloor$ and $I=1+8s$. The latter counts the
dummy and at most four high jobs across each of $2s$ boundaries.
We try all dyadic widths in $[v/2,c_0]$ and shorten only the
dummy in the witness. The ordinary peak in trial units is at most
$1.47+.002$, and the coarse rounding affects no window.
Thus the reconstructed windows have total length at most
$7200c_0<.01$. Outside them the high profile is nonincreasing
between successive group starts, individual starts and window
boundaries. Their number, counting also the sorted replacement
of the dummy, is below $R_0$. Apply the low insertion test above.
This completes the intermediate case without ever assigning the
short tall durations to prescribed exact totals.

\subsection{Many short gaps}\label{sec:many}

We are left with gaps shorter than $v$ or longer than $1/2-3c_0$.
Suppose the shorter gaps have total length greater than $u$. No single
one gives us width $v$. We find a region $W$ containing many of them
in which the low load changes little. We then rearrange the high jobs
inside $W$ to make room for a dummy of width $v$.

In this case we also omit medium jobs of duration at most $x$.
There are at most two of the large gaps. Cut at their endpoints,
the midpoint and those low endpoints that would bring the
accumulated endpoint mass strictly above $.02$, counting both
starts and ends by height, resetting at each such cut.
There are at most $10+100U$ resulting parts. Interior endpoint
mass in each part is at most $.02$. Some part outside the large
gaps has total uncovered length at least $u/(10+100U)>2000v$.

Trim this part to the first and last complete tall jobs, inclusive.
At each edge one may lose part of a tall job and at most one gap
of width at most $v$. Starting with the first complete tall job,
continue through the first tall job for which the intervening
gap sum reaches $1000v$. This gives the interval $W$ below.
Only endpoint mass strictly inside $W$ is needed. When trimming,
a part with no complete tall job could contain at most two partial
tall jobs and one intervening gap, so our choice always succeeds.

Call a tall job \emph{huge} if its demand exceeds $.6$. Every retained
medium or low job has duration greater than $10^6v$. Let $f$ be the
retained low load. The interval $W$ lies on one side of the midpoint
and has a tall job against each endpoint on the inside. No tall job
crosses either endpoint. The total demand of low starts and ends
strictly inside $W$ is at most $.02$, counting both at ties. Its gaps
have length at most $v$ and total length $q\in[1000v,1002v]$.

We will modify a subinterval of $W$ and put the dummy inside it at
peak at most $3/2$. The high jobs in this subinterval will form a
constant number of sorted runs. On the complement we apply the block
construction at peak at most $1.48$ with the retained low jobs, cutting
also at the ends of $W$ and of the modified subinterval. All high jobs
crossing these cuts are frozen. Because the total low endpoint mass
inside $W$ is at most $.02$, each unmodified portion of $W$ needs
only one ordinary block. The special construction may move some
low jobs, increasing the load only in the opposite half and by at most
$.02$ there. Ordinary blocks are built before any such low jobs move.
Throughout the proof every freely sorted list is in nonincreasing
order of demand, with medium and tall portions treated as separate
runs.

In the source, every medium job meeting the interior of $W$ meets
a tall job in $W$, since the gaps are shorter than the job and both
ends are covered. At such a point $f<1-.4-.5=.1$, so $f\le .12$
throughout $W$ by the bound on endpoint mass. Huge jobs are disjoint
from all other high jobs. One medium job and one non-huge tall job
together with the low jobs give load at most $.5+.6+.12=1.22$.

The obstruction to sorting the medium jobs is that two of them can
overlap inside a gap. We call such a gap a \emph{double gap} if the
overlap has positive length. There are exactly two medium jobs involved in such
a gap, one $A$ entering the gap from the left and ending there and the
other $B$ beginning there and continuing to the right. Indeed each
medium meeting the gap must meet a neighbouring tall interval.
At most one medium can cross each edge of the gap, since two medium jobs
cannot overlap a tall job in the source. This also shows that
consecutive double gaps are separated by at least $10^6v-2v$, since
the outgoing medium job of the first must end by the end of the next one.

We distinguish two possibilities. If enough uncovered time lies
between double gaps, we concentrate the overlap of medium jobs near
one end of the region and reserve space at the other. Otherwise we
can discard the double gaps and still find a long enough sequence of
ordinary gaps.

Consider first the situation with at least three double gaps. Denote
the first by $[e,s)$, the second by $[a,b)$ and the last by $[c,d)$.
Assume that the total gap length $g$ in $[a,d)$ is at least $4v$.
We modify $[s,d)$. No tall job straddles $s,a,d$.
Let $A,B$ be the incoming and outgoing medium jobs at the second gap, and
$Z$ the outgoing medium at the last. Keep $A,Z$ fixed. Other than
$A,Z$, all medium jobs in $[a,d)$ are contained in it, with $B$ among
them. Write $H$ for the total length of huge jobs there. These contained
medium jobs have total length at most $d-a-H+g$, because medium depth
is at most one outside gaps and at most two inside, and is zero on
huge intervals. Put them consecutively starting at $a-4q$, with $B$
first and the rest sorted by decreasing height. They finish by
$d-H-3q$. The only new double-medium portion lies inside $[a-4q,b)$,
where the two jobs are $A,B$. The beginning of this new list lies
strictly inside $A$.

Pack the non-huge tall jobs of $[a,d)$ consecutively starting at $a$,
then the huge jobs in a sorted run, leaving $[d-g,d)$ free of tall
jobs. The huge sequence begins at $d-H-g$, after the contained medium jobs end.
The interval $[d-g,d-g+v)$ ends by $c$, hence before $Z$, and can
host the extra job, since it is free of medium jobs and $f\le .12$.

It remains to arrange the tall jobs over the double-medium portion.
Consider the outer intervals $L=[a-12q,a-6q)$ and
$R=[b+6q,b+12q)$. In the source they are contained in $A,B$,
respectively, by the duration assumption, and lie in $[s,a)$ and
$[a,d)$, respectively.
Write $f_L,f_R$ for the demands of the low jobs covering all of $L,R$,
respectively. Every low job active anywhere in $[a-4q,b)$ covers
one of $L,R$, since its length exceeds $10^6v$ and the distance
between their extreme endpoints is smaller. Therefore
$f(t)\le f_L+f_R$ there. Each source tall job $i$ meeting $L$ satisfies
$f_L+h_A+h_i\le1$, and each source tall job $j$ meeting $R$ satisfies
$f_R+h_B+h_j\le1$. Both sets are nonempty and contain only non-huge
tall jobs. Hence any of these tall jobs $k$ fits over the double
medium portion, since $f_L+h_A\le.5$, $f_R+h_B\le.5$, and on one
side we can include $h_k$ under the unit bound. Each set has total
duration at least $5q$, as all gaps in $W$ total just $q$.
Use the right set as a sorted initial group of the non-huge tall
sequence from $a$, sorting the remaining jobs separately. The
right set covers at least $[a,b)$ in the new schedule.

On $[s,a)$ the source medium jobs are disjoint, since there are no
double gaps there. Rearrange these source jobs before adding the new
portion of $B$.
If there are huge jobs, delete their intervals from the high schedule,
then insert their combined length at the first deleted position, in
sorted order. This does not move the initial or terminal crossing medium,
including $A$, since every deleted interval is outside both of
these boundary portions. In the segment after the merged huge run (or all of
$[s,a)$ if absent), all tall jobs that met $L$ are available, since
they occurred after every huge job. Put them in a sorted group flush
against $a$, covering at least $[a-4q,a)$. In the remaining space of
each segment the other non-huge tall jobs fit as a sorted consecutive
group, since their total length is unchanged. Sort contained medium jobs separately in each of the two
segments, preserving crossing medium jobs and the fixed $A$. Only a constant
number of sorted runs have been used. Outside the protected portion,
a single medium and a non-huge tall job, or a huge job alone, fit with
the low load. In this case no low job moves.

It remains to consider the situation in which there are at most two
double gaps or the gap length from the second to the last is less
than $4v$. We claim that there is a subinterval $J$ with
tall jobs against its inside endpoints, no tall crossing either boundary,
no double gaps, and gap sum at least $300v$. Indeed, if there are at
most two double gaps, discard them. Otherwise discard the first double
gap and the interval from the beginning of the second through the end
of the last. In either case we lose less than $5v$ of gap length and
obtain at most three nonempty intervals. One of them has gap sum at
least $(1000v-5v)/3>300v$. Use ordinary blocks on the unmodified
complement.

The medium jobs on $J$ are now disjoint. We will move the tall jobs
towards one end and find room for the dummy near the other. By reflection
suppose $J$ lies on the left of the midpoint. We first identify a subinterval
$[l,r)\subseteq J$ to modify, with no tall straddling a boundary
and total gap length $g\ge 40v$ satisfying one of the following three conditions.
\begin{enumerate}
  \item there is no huge job and the interval ends with a tall job,
  \item there is no medium job,
  \item there is no medium crossing either boundary, and every huge
        job ends by the start of the final medium job.
\end{enumerate}
An endpoint gap of length at most $v$ may be included in the latter
two cases.
If there is no huge job, use $J$. Otherwise consider the part before
the first huge job, the part after the last huge job and, if these
jobs are distinct, the interval between them. One part carries
at least $100v$ in gaps. In either outer part drop an initial or final
gap if necessary, at loss at most $2v$, to get the first case.
In the middle part no medium crosses either boundary. If any medium
occurs there, split at the start of the first huge job after the last
medium job, allowing the final huge job that delimits the interval.
The suffix has no medium job, and the prefix has the property in the
third case. Choose the part with the greater total gap length.
In the case with no medium job, trim any outer gap whose outside
delimiting huge job has been lost, if needed to ensure a positive tall
duration and a last tall end $\xi\in[r-v,r]$. The loss is at most $2v$.
All the candidate intervals used here have gaps of length at most $v$,
so in particular none of the selected regions consists of a single gap.

In the first case leave medium positions unchanged for now. In the
third, collect all huge jobs in a sorted run flush at $l$. Pack
the medium jobs in one consecutive run ending at the original end of
the last medium, keeping that last job in place and sorting all the
others. Indeed the huge intervals and the medium intervals are
pairwise disjoint and all lie between $l$ and that final end, so
the huge run finishes by the start of the medium run. In the first
and third cases place all non-huge tall jobs
as a sorted group flush to the left after any huge jobs. In the second
case simply sort all tall jobs from the left. Thus $[r-g,r)$ remains
free of tall jobs. In the second case any original tall job with the
low profile fits at peak $1.02$ by oscillation. In the other cases
the bound $f\le .12$ suffices whenever a medium is present, and if
there is none use the second case.

Write $\xi\in[r-v,r]$ for the last original tall end in the region.
The medium profile on $[\xi-4v,\xi)$ still equals its source profile. In
case three this holds because the last medium was fixed, its duration is greater
than $10^6v$, and there were no later medium jobs. If a medium finishes
in $[\xi-v,\xi)$ with no original tall present immediately to the left of
its end, replace $\xi$ by the beginning of the gap immediately to the
left of that end (including when the end is at the right boundary of
the gap). This decreases $\xi$ by at most $2v$. At most one medium end
was relevant and no earlier end lies in the resulting marker, as medium
ends in the region are separated by the length of the later medium.
Let $S=[\xi-v,\xi)$. It is contained in $[r-g,r)$, and for every point
in $S$ carrying a medium there is a point at or after it, still in
$S$, with the same medium and an original tall job. For a terminal
medium ending at $\xi$ use the tall job immediately before $\xi$.
In the first case keep fixed all medium jobs meeting $S$ or
crossing a boundary of $[l,r)$. Only constantly many are fixed, by
disjointness and the duration bound. Cut also at the endpoints of
$S$, and sort the remaining jobs in each component of the available
space separately, preserving their components. This leaves the medium
profile on $S$ unchanged.

Move every low job ending strictly inside $S$ to finish at time one.
Each such job has duration at most $1/2$, and the moved job is absent
throughout $S$. Their total demand is at most $.02$ by endpoint mass.
The new low load is nondecreasing on $S$ and bounded above there by
the original low load pointwise. At each point of $S$ with a medium,
use the later point with that same medium and an original tall job to
deduce that the new low-plus-medium load is at most $.5$. At any
other point use a tall job immediately before $\xi$ and nonnegativity
of the medium load. Thus a job of demand one fits throughout $S$
at peak at most $3/2$.
The relocated low jobs increase load only in the opposite half and
can be charged to the ordinary-block slack. Reflection handles a
region on the right. Within each freely chosen group the argument
permits either order, so its final order in the actual coordinates
can always be nonincreasing.

Both constructions give a dummy of width $v$. To apply
\cref{lem:runspare}, we count the sorted runs of high jobs, treating
each frozen job as a separate run. The special part used fewer than $100$
such runs (at most two lanes on either side of the merged huge
run and a constant number of separately protected groups).
The ordinary blocks use fewer than $20(10+100U)$ runs including
all crossing jobs. Split each at the tall threshold and apply
\cref{lem:runspare}, using $g=v$ and restricting the search to
nonincreasing runs in the final coordinates, as certified above.
The same search finds the starts of the retained low jobs, so we
need never identify which ones were moved in the proof. Both the high load and the tall load alone are
nonincreasing on fewer than $R_0$ pieces, cutting at all run starts.
The two insertion tests restore the omitted low and medium jobs.

\section{Scheduling around one or two long gaps}\label{sec:long}

It remains to consider the last three rows of \cref{tab:cases}.
The gaps shorter than $v$ now have total length at most $u$, and all
other gaps are long. If there is no long gap, a result of Eberle et al.\
gives one sorted run, as we recall in \cref{sec:finish}. Here we show
how to find the runs when there are one or two long gaps. We use
the stretching and rearrangement ideas of Eberle et al.~\cite{ehrw}
and allow the allocation of processing time to the two ends of the
horizon to change.

We apply \cref{lem:adaptive-sweep} with $y_0=\eps/1000$. Each retained
non-tall job has duration greater than $y_0>100u$. We compare cumulative
processing times at the $m=\lceil1/\eta\rceil$ possible rounded heights.

For a set $X$ of tall jobs, let $Q_X(h)$ be the total duration of
jobs in $X$ whose rounded height $\widehat h_j$ is at most $h$.
\[
  Q_X(h)=\sum_{j\in X:\,\widehat h_j\le h}p_j .
\]
In a decreasing run on $[p,q)$ these jobs occupy the suffix of
length $Q_X(h)$. Thus $Q_X(h)\ge q-t$
implies that the height at $t$ is at most $h$. In an increasing run
they occupy the prefix of this length. Here we will prove
$Q_X(h)\ge t-p$ throughout an open cell on which the set of
active jobs is constant. Applying this bound just to the right of
$t$ gives the strict inequality needed at the prefix endpoint.
It is enough to check all such cells, since loads of half-open
intervals are right-continuous. A comparison between two cumulative
functions on rounded levels holds also at arbitrary thresholds by
rounding the threshold down.

For one long gap, we place the highest jobs of each run at the
outer end. A bundle may contain jobs from both sides of the gap,
so a small amount of tall processing may change sides.

\begin{lemma}[One long gap]\label[lemma]{lem:one-long-gap}
  Let $u>0$. Suppose tall jobs have height greater than $1/2$, and all remaining
  jobs have height at most $1/2$ and duration at least $20u$.
  Suppose a unit-peak source has a maximal gap $[l,r)$ in the tall
  coverage with $r-l\ge 10u$. On each side of that gap the total
  uncovered time is at most $u$. Let $\eta>0$. Round each tall demand
  up to a multiple of $\eta$.
  One can list
  \[
    2^{O(1/u+\lceil1/\eta\rceil)}
  \]
  tall schedules, using only this many operations after linear
  preprocessing of the level lists. One of them admits
  a placement of all the other jobs at peak at most $3/2+\eta$.
  Each tall schedule consists of one nonincreasing run from time zero
  and one nondecreasing run ending at time one, possibly with an empty
  run. No restriction on the distinct tall durations is needed.
\end{lemma}
\begin{proof}
  Write $g_L,g_R$ for the total uncovered times in $[0,l)$ and $[r,1)$,
  respectively. By reflection suppose $g_L\le g_R$. The algorithm may
  try both orientations. Let $T_L=l-g_L$ and $T_R=1-r-g_R$ be the
  original amounts of tall processing on the two sides. We first choose
  the two tall runs, then move the non-tall jobs and check the peak
  on the outer portions of the horizon and across the gap.

  Bundle tall jobs at cap $u$ within each rounded level and keep
  longer jobs separate. There are $O(1/u+\lceil1/\eta\rceil)$ objects.
  Enumerate all binary assignments of the objects. For existence,
  keep the longer jobs on their source sides. Order the bundles by
  increasing rounded height, with arbitrary fixed ties. For each
  bundle let its source left mass be the total duration of its members
  that were on the left. Send this bundle left if the new left bundle
  mass \emph{before} this step is below the cumulative source left
  bundle mass \emph{through} this step. Otherwise send it right.

  After each step the new cumulative left mass exceeds the source
  one by an amount in $[0,u]$. Indeed if the old excess is $e$, the
  bundle has length $p$ and its source left mass is $a$, the new
  excess is $e-a$ when $e\ge a$ and $e-a+p$ otherwise.
  This proves the assertion even for mixed bundles. In particular
  it holds at each rounded height threshold, including the exactly
  assigned longer jobs. The final amounts are $T_L+\delta$ and
  $T_R-\delta$, with $0\le\delta\le u$. At any rounded height,
  if the left excess strictly below it is $e$, the changes in the
  upper tails are $\delta-e$ on the left and $e-\delta$ on the
  right. Both increases are at most $u$, so the weaker bound $2u$
  used below holds as well.

  Place the new left tall jobs in nonincreasing height order from zero
  and the new right tall jobs in nondecreasing height order flush with
  one. The two runs end and start at
  \[
    a=l-g_L+\delta,\qquad b=r+g_R+\delta,
  \]
  respectively. Write $H(t)$ for their rounded load.

  To fit the non-tall jobs around these runs, we first describe how to
  stretch one side. The idea is to double the length of every short gap
  on that side by delaying selected jobs. The jobs keep their durations.
  Consider the left side $[0,l)$. If $l>0$, there is tall
  coverage immediately before $l$. For each original gap $[c,d)$ in
  this side, add $d-c$ to the start of every selected non-tall job
  whose original start $s$ satisfies $c\le s<l$. Apply all these
  increments using original starts. The resulting jobs have load
  at most $1/2$ on $[0,l+g_L)$, provided they all originally started
  before $l$. To see this, between the expanded gaps subtract from time
  the total length of preceding gaps. Any active job covered the
  corresponding original tall point, since its start increment was at
  most that total and no later job could already have started.
  For a gap $[c,d)$ write $v$ for the total length of preceding gaps
  and $q=d-c$. In $[c+v,d+v)$ only jobs that started before $c$ can
  be active, and they covered the tall point immediately preceding $c$.
  If $c=0$ there are no such jobs. In $[d+v,d+v+q)$ every active job
  covered $d$. Indeed earlier jobs still active have original end
  greater than $d$, jobs starting within the gap have duration greater
  than $q$, and jobs originally starting at or after $d$ have not yet
  begun. This argument also allows a job ending inside a gap.
  After $l+g_L$ all active jobs originally crossed $l$ and together
  have height at most $1/2$. The reflected statement holds on $[r,1)$.

  Stretching suffices for jobs entirely on one side. Jobs reaching into
  the gap need a common shift so that we can compare their combined
  load with the source at a single time. Put $\Delta=g_L+\delta\le3u$.
  For a non-tall job with original endpoints $s,e$ use the following
  disjoint classes.
  \begin{itemize}
    \item For $e\le l$ apply left stretching as above. For
          $s<l<e\le r$ delay the job by exactly $\Delta$. Denote the combined
          new load of these two classes by $F_L$.
    \item For $s\ge l+g_R$ and $e>r$ use reflected stretching on the right.
          Write $F_R$ for their new load. They all start at or after $l$.
    \item Keep fixed the jobs with $s<l+g_R$ and $e>r$. Denote their
          load by $B$. Each covers $r$ if the class is nonempty.
    \item Delay the jobs wholly in $[l,r)$ by $\Delta$, and write $I$
          for their new load.
  \end{itemize}
  All jobs remain in the horizon, since $r+\Delta\le b\le1$.
  We have $F_R\le1/2$ by reflected stretching and $B\le1/2$ by the
  tall job starting at $r$ when $r<1$. We also have $F_L\le1/2$
  on $[0,l)$ because there delaying the jobs crossing $l$ by $\Delta$ in
  place of their stretching increments can only remove activity.
  On $[l,l+\Delta)$ any active job of $F_L$ with original end at most
  $l$ has original end greater than $t-g_L$, and any active job
  crossing $l$ started no later than $t-\Delta$. We will bound this
  band directly below. For $t\ge l+\Delta$ only crossers can remain
  in $F_L$, all of which covered the point immediately preceding $l$.

  We first check the parts of the new runs lying on their original
  sides of the gap. Here we use only the upper bound on the increase
  in processing time at or above any height.
  Consider $t<l$ covered by the new left run. We claim that
  $H(t)+F_L(t)+B(t)\le3/2+\eta$. The other classes are absent. If the bound fails, then
  $H(t)>1+\eta-B(t)$, since $F_L(t)\le1/2$. All jobs counted by
  $B(t)$ remain active up to $l$. Hence no original tall job in
  $[t,l)$ has rounded height at least $H(t)$.
  Choose an original tall point $y\in[t,t+u]$ with $y<l$. If $t$
  is uncovered, the gap containing it has width at most $g_L\le u$
  and ends strictly before $l$ by maximality of the long gap.
  Take its right endpoint. Among the jobs counted in $F_L(t)$
  let $E$ be the total demand of those with original end at most $y$.
  All the others, together with the jobs of $B(t)$, were active at $y$,
  so $F_L(t)+B(t)\le1/2+E$. A violation implies
  $H(t)>1+\eta-E$, in particular $E>0$. Each job counted by $E$ had
  original end in $(t-3u,t+u]$ and duration at least $20u$. Therefore
  $t\ge19u$ and every such job covered $[t-10u,t-3u)$.
  No original tall job there had rounded height at least $H(t)$ either.
  The original left mass of rounded height at least $H(t)$ was thus at
  most $t-7u$. The new left mass of those heights is at most $t-5u$,
  contradicting the descending order and the height at $t$.

  For the right run reflect about the midpoint and put
  $t'=1-t$, $l'=1-r$, working in open cells. The classes $F_L,I$
  have ended by $b$. Each reflected job counted by $F_R$ has been
  delayed by a number in $[0,g_R]$, its total class load is at most
  $1/2$, and each reflected fixed job active at $t'$ persists to $l'$,
  since originally $s<l+g_R<r<e$. The original side has at most
  $u$ uncovered time and is tall just before $l'$ if nonempty.
  These are exactly the hypotheses used in the preceding contradiction,
  together with the upper-tail increase bound $2u$, which holds on
  both sides. Thus the same exclusion of seven units of length $u$
  applies on the right. This step does not require cumulative
  lower-tail dominance on the right.

  The left run may extend into the original gap. Here we use the
  stronger fact that the left side has gained processing time at or
  below every height, or kept the same amount.
  For $l\le t<l+\Delta$ no job originally starting at or after $r$
  can be active, and $F_R(t)+B(t)\le1/2$ by charging these jobs to $r$.
  Also $I(t)=0$. If $t\ge a$ there is no tall job, and the two
  subclasses of $F_L$ individually have load at most $1/2$ by
  stretching and by crossing $l$, respectively. Suppose $t<a$ and
  write $S=a-t>0$. If $t<\Delta$ there are no delayed crossers and
  no jobs of duration at least $20u$ wholly before $l\le t$. Otherwise every
  job counted by $F_L(t)$ covered in the source the interval
  \[
    [t-\Delta,\min\{t-g_L,l\}).
  \]
  Indeed a job ending by $l$ has original end greater than $t-g_L$
  and original start at most $l-20u\le t-\Delta$. A crosser has
  original start at most $t-\Delta$ and end greater than $l$.
  The interval has length
  $\min\{\delta,l-t+\Delta\}\ge S+g_L$, since
  $S+g_L=l-t+\delta$, $t\ge l$ and $\Delta\ge\delta$.
  Consequently at least $S$ units of original left tall mass had
  rounded height at most $1+\eta-F_L(t)$. By cumulative dominance
  and descending order this bound holds at $t$ in the new left run.
  Together with the charge to $r$ this proves the required peak.

  We can now finish the comparison across the gap.
  On $[l+\Delta,r+\Delta)$ there is no tall job. Every job counted
  by $F_L+I$ covered $z=t-\Delta$ in the source. If $t<r-g_R$,
  all jobs counted by $F_R+B$ covered $r$ and have load at most
  $1/2$. Otherwise $z\ge r-g_R-\Delta\ge l+g_R$, so all jobs
  counted by $B(t)$ covered $z$ as well. In this case charge
  $F_L+I+B$ to the unit bound at $z$ and use $F_R\le1/2$.
  On $[r+\Delta,b)$ only $F_R+B$ remains and is at most one.
  Finally, any part of $[0,l)$ after the left run has load at most
  $F_L+B\le1$. This covers the full horizon.
\end{proof}

With two long gaps there are three regions of tall jobs. We can
still arrange them in two runs if the middle region is wide enough
to absorb the changes caused by assigning bundles. When it is very
narrow, a third run lets us absorb the entire middle region as well
as the rounding losses. The next lemma makes this choice without
requiring the algorithm to know the width of the middle region.

\begin{lemma}[Two long gaps]\label[lemma]{lem:two-long-gaps}
  Let $0<c_0\le10^{-4}$ and $0<u\le c_0/100$.
  In a source of peak at most one, let tall jobs have height greater than $1/2$.
  All other jobs have height at most $1/2$ and duration greater than $100u$.
  Suppose the tall coverage has two distinct maximal gaps
  $[a,b),[c,d)$ of length at least $1/2-3c_0$ each,
  and its remaining gaps have total length at most $u$.
  Round tall heights up to multiples of $\eta>0$ and set
  $m=\lceil1/\eta\rceil$. After linear preprocessing of the level
  lists one can enumerate $2^{O(1/u+m)}$ assignments, with polynomial
  work in $1/u+m$ per assignment. One admits a placement of peak at
  most $3/2+\eta$ with the other jobs. Each assignment specifies up to
  three disjoint tall runs, allowing empty runs. The left run decreases
  from zero, the right run increases with possibly free end, and an
  optional spare run decreases with free start. The spare run may
  precede or follow the right run. All demand orders are weak.
\end{lemma}
\begin{proof}
  The long gaps divide the horizon into five consecutive intervals,
  in the order
  \[
    \underbrace{[0,a)}_{A}\quad
    \underbrace{[a,b)}_{\text{first gap}}\quad
    \underbrace{[b,c)}_{B}\quad
    \underbrace{[c,d)}_{\text{second gap}}\quad
    \underbrace{[d,1)}_{C}.
  \]
  The middle interval has length $w=c-b>0$.
  Let $P_I$ be the tall processing originally in $I$, and
  $g_I=|I|-P_I$ for $I=A,B,C$. Thus
  $|A|+|B|+|C|\le6c_0$ and $g_A+g_B+g_C\le u$.
  Maximality gives tall coverage just before $a$ if $a>0$, at $b$,
  just before $c$, and at $d$ if $d<1$.

  Call a non-tall job \emph{local} if contained in one of $A,B,C$.
  Temporarily remove all local jobs. Write $s,e$ for the original
  endpoints of a non-tall job. In $A$ the remaining non-tall load
  is nondecreasing and at most $1/2$, since all such jobs reach
  $a$ and meet the tall job just before $a$. In $C$ it is
  nonincreasing and at most $1/2$ by reflection. These assertions are
  vacuous for an empty outer interval.

  The total tall duration $S$ determines the two scales $v_*$ and $g$.
  \[
    S=P_A+P_B+P_C,\qquad v_*=\min\{u,S/10^4\},\qquad g=S/100.
  \]
  The algorithm knows $S$ from the input. If $S=0$, it skips this search
  before forming any bundles, since two distinct gaps must be separated
  by a tall job. Otherwise it tries both choices of bundle cap and
  enumerates all assignments to the indicated runs. The third run,
  when present, has length at most $g$.
  \[
    \begin{array}{c@{\qquad}c@{\qquad}c}
      \text{Condition in the source} & \text{Bundle cap} & \text{Runs available} \\
      \midrule
      w\ge 5v_* & v_* & \text{left and right} \\
      w<5v_* & g/(100m) & \text{left, right and spare}
    \end{array}
  \]
  Only the proof needs $w$ to choose a construction. We may reflect
  the source independently in each case.

  Suppose first that $w\ge5v_*$. We will increase the tall processing
  on the left by an amount $x\le4v_*$, delay some jobs by $x$ and
  advance others by $w-x$. To leave room for the local jobs, we first
  choose the orientation. Let $M$ be the maximum local load over
  tall-covered points in $(21u,1-21u)$ away from source endpoints.
  If there are local jobs, each has more than half of its duration on
  this set, since its duration exceeds $100u$ and the remaining gaps
  have total width at most $u$. Orient time so that a maximising point
  lies in $B$ or $C$. If there are no local jobs put $M=0$.

  Bundle by rounded level at cap $v_*$, keeping longer jobs separate.
  Since $S/v_*=\max\{S/u,10^4\}$ there are $O(1/u+m)$ objects.
  Enumerate assignments to the left or right run. For the existence
  proof put the longer jobs on their original sides, taking $A$ as
  left and $B\cup C$ as right. In increasing order of rounded height
  on the bundles, take the shortest suffix whose members have at
  least $2v_*$ of original right mass, and send the entire suffix
  to the left. If the total right mass in bundles is below $2v_*$,
  send all bundles left. Otherwise the suffix has right mass at most
  $3v_*$. On the preceding bundles apply the rule from
  \cref{lem:one-long-gap} with cap $v_*$. The cumulative left excess
  is in $[0,v_*]$ before the suffix and is nondecreasing thereafter.
  In particular its final value $x$ is at least $2v_*$ and at most
  $4v_*$ in this latter case. When the original right mass
  in bundles is below $2v_*$, the excess is nondecreasing throughout
  and $x<2v_*$.

  Thus $0\le x\le4v_*\le w$, and at every rounded height the change
  in cumulative left mass at or below it belongs to $[0,x]$.
  This also holds if the suffix cut splits a tied level, by considering
  the end of the level. The corresponding right mass decreases by
  at most $x$. Neither the suffix nor the source masses are used by
  the algorithm.

  This assignment determines how far to shift the non-tall jobs.
  Place the left run in decreasing order from zero and the right run
  in increasing order ending at one.
  Put $r=w-x$. The outer runs have lengths $P_A+x$ and $P_B+P_C-x$.
  Write
  \[
    U=1-(P_B+P_C-x)=d+g_C-P_B+x=d-r+g_B+g_C
  \]
  for the start of the right run. Thus the left run ends by $a+x$
  and the right run starts no earlier than $d-r$.
  For each remaining non-tall job with original endpoints $s,e$, the
  new start is
  \[
    s'=\begin{cases}
      s+x & \text{if } s<b \text{ and } e\le1-x,\\
      s-r & \text{if } s\ge b \text{ and } e\le d,\\
      s   & \text{otherwise.}
    \end{cases}
  \]
  These moves respect the horizon. No job originally starting at
  or after $b$ can be present before $a+x$, since
  $b-r-(a+x)=b-a-w>0$. For $t<a$, every active non-tall job started
  before $a$ and crossed $a$ originally, so the non-tall load is at most
  $1/2$. For $a\le t<a+x$, the fixed jobs present all cover $b$
  in the source and have total height at most $1/2$.
  The delayed jobs present covered $[t-x,a)$ in the source if $t\ge x$,
  since local jobs were removed. The original tall mass in that interval
  is at least $a-t+x-g_A=P_A+x-t$. Thus the left cumulative bound and
  descending order give compatibility with these delayed jobs up to
  rounding error $\eta$. If $t<x$ the delayed jobs are absent.
  In this argument and below, at an equality of masses one can evaluate
  strictly inside the current constant-load interval and take a right limit.

  On $[a+x,b+x)$ the delayed jobs are charged to the source at $t-x$,
  with load at most one. Every other job present covered the point just
  before $c$. Indeed an advanced job has original start at most $t+r<c$
  and cannot be local in $B$, and the fixed jobs present also reach $c$.
  Hence their total is at most $1/2$. On $[b+x,d-r)$ the advanced jobs
  and the fixed jobs starting at or after $b$ are charged to $t+r<d$.
  All other jobs present covered $b$ and cost at most $1/2$.

  On $[d-r,d+x)\cap[0,1)$ the jobs with $s<b$ present originally
  covered all of $B$, since even their delayed versions have
  $e>t-x\ge d-w>c$. They have total height at most $1/2$.
  Every advanced job has ended by $d-r$. Therefore any other job
  present is fixed, has $s\ge b$ and $e>d$, and has $s<d$ by the
  removal of locals in $C$. Together these jobs have height at most
  $1/2$ (there are none when $d=1$). For $t\ge d$ these latter
  jobs covered $[d,t]$. Consequently every original tall job in $B$,
  and every original tall job meeting $[d,t]$ when $t\ge d$, fits the
  current load at peak $3/2$ before rounding. More explicitly, if
  the two loads just bounded are $f_1,f_2$, a job from $B$ has
  height at most $1-f_1$ and one meeting $[d,t]$ in $C$ has height
  at most $1-f_2$. Both bounds are at most $3/2-f_1-f_2$.
  Apply the right cumulative bound at $3/2+\eta-f_1-f_2$.
  The new right run has compatible mass at least
  \[
    P_B+\max\{0,t-d-g_C\}-x\ \ge\ t-U .
  \]
  Its increasing order gives the desired bound. From $d+x$ on,
  all non-tall jobs present originally covered $d$. Their combined
  demand is at most $1/2$ if this final interval is nonempty.

  We have verified the peak everywhere except for the local jobs that
  we set aside. The choice of orientation now gives room to restore them.
  Use the fixed interval $[1/8,1/4)$ inside the first large gap.
  Throughout this interval the jobs in the
  delay class are charged to a single source point at each
  time, hence cost at most one. Membership in that class includes
  the case $x=0$. No job with $s\ge b$ can reach this interval,
  since $b-w>1/4$. Any other job present there has original end
  greater than $1-21u$. The set of tall-covered points used to define
  $M$ is preserved by reflection. Every local job has more than half
  of its duration on these points,
  because its duration exceeds $100u$ and the total remaining gap
  length is at most $u$. In particular each local job has height at most
  $M$ and their total area is at most
  $2M(|A|+|B|+|C|)\le12c_0M$. If $M=0$ there is nothing to restore.
  Otherwise, at a maximising point in $B$ or $C$
  all the fixed jobs present anywhere in the shelf interval were active,
  since that point is after $1/4$ and strictly before $1-21u$.
  Their combined height is thus at most $1/2-M$.
  Order the local jobs by nonincreasing duration and
  fill consecutive columns to height $M$, starting a new column
  whenever the next job fails to fit. The first column has width at most
  $6c_0$. Multiplying each subsequent width by $M$ gives at most
  the combined area of the preceding column and the first job of the
  new column. Each job is charged at most twice. The total width is
  at most $6c_0+24c_0<1/8$, as required.

  This completes the construction for $w\ge5v_*$.

  Now suppose that $w<5v_*$. We start again from the source with the
  local jobs set aside. Since
  \[
    w<5v_*\le S/2000=g/20,
  \]\nopagebreak
  a spare interval of length $g$ can accommodate the tall processing
  of $B$ and still leave room for bundles that cross an allocation
  boundary. To create this interval we adapt the rearrangement of
  Eberle et al.~\cite[Algorithm~9]{ehrw} while keeping the two outer
  runs sorted. Reflect the source so that $[c,d)$ is the shorter gap.
  Write
  \[
    W=d-c,\qquad Z=|A|+|B|+|C|,\qquad G=(1/2-W)/50 .
  \]
  Then $S\le Z\le6c_0$, $W\le(1-Z)/2$, and
  \[
    g\le Z/100\le G\le3c_0/50,\qquad
    |c-1/2|\le3c_0,\qquad d\ge1-Z .
  \]
  In particular $G>0$ even if the total tall duration is arbitrarily
  small. Only the existence proof uses $G$. Set aside the tall jobs
  of $B$ as well. We first construct the spare interval with the tall
  heights unrounded, then restore the local non-tall jobs, and finally
  assign the bundles. All references to original endpoints, loads and
  tall jobs refer to the oriented source \emph{before} either removal.

  We can immediately sort the tall jobs of $A$ in decreasing order
  flush at zero and the tall jobs of $C$ in increasing order ending
  at one. Together with the nonlocal non-tall jobs at their original
  positions these runs have peak at most one. For example, on $A$,
  if the non-tall load at $t$ is $f(t)$, every source tall job taller
  than $1-f(t)$ in $A$ had to finish by $t$, by monotonicity of $f$.
  Their total duration is at most $t$, and after sorting they form
  the initial segment. Reflect for $C$. Let $T_C$ be the sorted
  right load and $f_C$ the original nonlocal non-tall load on $C$.
  In particular
  \[
    \operatorname{supp} T_C\subseteq [1-P_C,1)\subseteq[d,1),
    \qquad T_C(y)+f_C(y)\le1\quad(d\le y<1).
  \]
  Here the support is the set of occupied times. This comparison will
  allow us to move the right run if necessary.

  To place a dummy of demand one, we need a strip of width $G$ with
  load at most $1/2$. We first try to obtain it inside the shorter
  gap. If this fails, we will translate the sorted right run and use
  the space it leaves at the end of the horizon.

  Among the remaining non-tall jobs let $J$ consist of those with
  $s\ge c$ and $e\le d+G$. They all have duration at most $W+G$.
  For $i=1,2$ let $M_i$ be the jobs in $J$ covering the entire
  interval $[\alpha_i,\beta_i)$, where
  \[
    (\alpha_1,\beta_1)=(1/2+G,1/2+2G),\qquad
    (\alpha_2,\beta_2)=(d-2G,d-G).
  \]
  We have $\beta_1<.82<.90<\alpha_2$ and $c<\alpha_2<\beta_2<d$
  by the bounds above. The first test interval can start before $c$,
  in which case $M_1$ is empty.

  If either set has total demand at least $1/2$, choose the first such
  set in this order. In order of increasing source start take a
  shortest prefix reaching that demand. Start all but its last job
  at zero. They end by $W+G=1/2-49G$ and have total demand below
  $1/2$. The last job has demand at most $1/2$.
  \begin{itemize}
    \item For $i=1$ start the last job at $\beta_1$. It ends by
          $\beta_1+W+G\le1$. Here $c\le\alpha_1$ since $M_1$ is nonempty.
    \item For $i=2$ start it at $W+G$. Its old start was greater than
          $\alpha_1$, since all members of $M_2$ starting by $\alpha_1$
          belong to $M_1$ and their total demand is less than $1/2$.
          Its new end is strictly before
          $W+G+d+G-\alpha_1=d-49G<\alpha_2$.
  \end{itemize}
  Thus the moved groups are disjoint, and the chosen interval is
  inside the gap. It loses at least $1/2$ load and sees no moved
  job. It accommodates the dummy. Elsewhere the increase is at most
  $1/2$.

  Now suppose both sets have demand below $1/2$. Translate $M_2$ left
  by $c$ into $[0,W+G)$. Also set aside for later all remaining jobs
  of $J$ with $d-2G\le s<d$. Call them late jobs. They lie in
  $[d-2G,d+G)$, hence have total area and maximum duration at most
  $3G$. The moved $M_2$ adds less than $1/2$ load. On $[d-G,d)$
  every remaining non-tall job belongs to one of the classes
  \[
    L=\{j:s_j<c<e_j\},\qquad
    R=\{j:c\le s_j<d,\ e_j>d+G\}.
  \]
  Indeed a job of $J$ still at its old position and active there
  would have $e>d-G$. If $s\le d-2G$ it belonged to $M_2$ and was
  translated. If $s>d-2G$ it was set aside. The translated jobs
  end before $1/2$. All jobs of $L$ together cost at most $1/2$
  by the \emph{original} tall job just before $c$, even though that
  job was removed with $B$.

  If the non-tall load on $[d-G,d)$ is everywhere at most $1/2$,
  place the dummy there. Otherwise $R$ is nonempty and $d+G<1$.
  In this last situation the jobs of $L$ and $R$ together may cost
  more than $1/2$. We compare them with the source at two different
  times.

  Translate \emph{only the sorted right tall run} left by $G$.
  It now occupies $[1-P_C-G,1-G)$, starting no earlier than $d-G$.
  \Cref{fig:shift} illustrates the case of equality.
  Before $d-G$ this move adds no load. For $d-G\le t<d$,
  every active job of $R$ satisfies
  $s\le t<t+G<d+G<e$. Thus $t+G\in C$ and its source load there
  includes all these jobs. With $\ell(t)$ and $r(t)$ denoting the
  active loads of $L$ and $R$, respectively, we get
  \[
    \ell(t)+r(t)+T_C(t+G)
    \ \le\ 1/2+f_C(t+G)+T_C(t+G)\ \le\ 3/2 .
  \]
  The first term uses the original tall job just before $c$, while
  the other two use the bound for the sorted right run at $t+G$.
  This also covers the contact $1-P_C-G=d-G$.

  On $[d,1)$ every remaining non-tall job present originally
  crossed $d$, because all locals
  were removed and the translated $M_2$ ended before $1/2$.
  Together these jobs cost at most $1/2$ by the original tall job
  starting at $d$. On $[d,1-G)$ the tall run adds at most one.
  On $[1-G,1)$ it is absent, so the dummy fits there.

  \begin{figure}[tbp]
    \centering
    \begin{tikzpicture}[x=1.01cm,y=.84cm,font=\small,
        run/.style={draw=blue!45!black,fill=blue!14,semithick},
        guide/.style={densely dotted,black!55}]
      \fill[black!6] (4.8,0) rectangle (6.2,4.8);
      \foreach \x/\lab in {1.4/c,4.8/d-G,6.2/d,7.6/d+G,9.6/1-G,11/1}{
          \draw[guide] (\x,0) -- (\x,4.8);
          \node[below] at (\x,0) {$\lab$};
        }
      \node[left] at (0,4.52) {job in $L$};
      \node[left] at (0,3.94) {job in $R$};
      \draw[fill=black!13] (.45,4.35) rectangle (5.95,4.69);
      \draw[fill=black!13] (3.3,3.77) rectangle (8.75,4.11);
      \draw[blue!45!black,thick] (5.5,3.65) -- (5.5,4.84) node[above] {$t$};
      \draw[blue!45!black,thick] (6.9,3.65) -- (6.9,4.26) node[above] {$t+G$};
      \node[left] at (0,2.52) {sorted run};
      \node[left] at (0,.5) {shifted run};
      \foreach \x/\y in {6.2/2.1,4.8/0}{
          \begin{scope}[shift={(\x,\y)}]
            \draw (0,0) ++(-\x,0) -- ++(11,0);
            \draw[run] (0,0) -- (0,.55) -- (1.45,.55) -- (1.45,.85)
            -- (3.1,.85) -- (3.1,1.15) -- (4.8,1.15) -- (4.8,0) -- cycle;
          \end{scope}
        }
      \draw[->,semithick,blue!45!black] (6.9,1.98) -- (5.5,.67)
      node[midway,left] {$G$};
      \draw[draw=black!65,fill=white,dashed,semithick] (9.6,0) rectangle (11,1.15);
      \node[font=\footnotesize] at (10.3,.57) {spare};
    \end{tikzpicture}
    \caption{The translation in the second case of \cref{lem:two-long-gaps},
      shown for $P_C=1-d$ and with the distances exaggerated. At a time $t$ in
      the shaded strip, each active job in $L$ was present just before $c$.
      Each active job in $R$ is still present at $t+G$, where we compare its
      load with the sorted right run before translation.}
    \label{fig:shift}
  \end{figure}

  In every construction the dummy now fits. We must put back the local
  jobs and, when there are any, the late jobs without using its space.
  At least one of $[.82,.85)$ and $[.87,.90)$ still has peak at
  most one. Both lie inside the second gap, away from the dummy
  and the tall runs. All jobs moved to start at zero or translated
  left by $c$ end before $1/2$. In case $i=1$ the last job was
  delayed by at most $\beta_1-c\le3c_0+2G<.001$. Only the strip
  after its old end can add load, and it misses at least one of the
  two intervals. In case $i=2$ the last job was advanced. If its
  new end exceeds $.82$, its duration exceeds $.32$ and its old
  start was less than $.68$, so it cannot add load after $.82$.

  The set-aside non-tall jobs have total area at most $Z+3G$,
  maximum duration at most $6c_0$ and demand at most $1/2$ each.
  Use the column argument above at height $1/2$. The width required
  is at most $6c_0+4(Z+3G)<.03$, so they fit in the selected interval.
  This completes the spare-interval construction.

  We now pass from this geometric construction to an assignment that
  the algorithm can enumerate. The proof gave us width $G$, but the
  algorithm only needs the lower bound $g\le G$.
  Use the known cap
  \[
    q=g/(100m)=S/(10^4m).
  \]
  Bundle by rounded tall height at cap $q$, keeping longer jobs
  separate. There are at most $m+2S/q=O(m)$ objects, even for
  arbitrarily small $S$. Enumerate assignments to the left run,
  the right run and a third run of total length at most $g$.
  For existence, keep longer jobs from $A,C$ on their respective sides
  and send longer jobs from $B$ to the third run. At each level
  concatenate the bundles in fixed order. Partition this length into
  three capacities equal to the original durations of the bundled
  jobs at that level in $A,C,B$, in that order. Keep bundles wholly
  in the first two capacities on the corresponding sides. All others
  go to the third run, including bundles crossing a cut in their
  interior. There are at most two such crossing bundles per level.
  Thus its total length is at most
  \[
    P_B+2mq\le w+2mq < (1/20+2/100)g<g\le G .
  \]
  At each rounded height each outer run has only lost length, even
  when the members of one bundle came from all three regions.
  Consequently, for every threshold, the duration at or above it
  has not increased. This duration is a prefix measured from zero
  on the left and a suffix measured from the \emph{current} right
  endpoint ($1$ or $1-G$) on the right. Keeping these anchors fixed
  gives pointwise domination by the old sorted profiles rounded up.
  Put the spare run in decreasing order at the start of the dummy,
  leaving its unused tail empty. Rounding adds at most $\eta$ at any
  time because the three runs are disjoint.

  The search uses only the exact length per assigned level. It does
  not include a dummy or a constraint involving $G$. Give the right
  end and the spare start free coordinates in \cref{lem:finite},
  trying both relative orders of these runs. The witness just obtained
  satisfies these constraints. Its shifts, shelves, choices of jobs
  in $M_i$ and even the unknown anchor $1-G$ need never be recovered.
\end{proof}

The need to compare two different times in \cref{fig:shift} can be
seen with just five jobs. In the following example the load from
$L$ and $R$ exceeds $1/2$, and the peak after the translation comes
arbitrarily close to $3/2+\eta$.

Take $D=10^8$ ticks, $c_0=10^{-4}$, $u$ equal to one tick and
$\eta=.001$. Write the following times in ticks. Set
$c=D/2$, $b=c-1$, $a=4999$ and $d=D-5000$.
For $0<\alpha<.0005$, take exactly these five jobs in the source.
\[
  \begin{array}{c|ccccc}
    \text{interval} & [0,a) & [b,c)     & [d,D)      & [b,d)     & [c,d+101)  \\
    \hline
    \text{demand}   & 1     & .5+\alpha & .75+\alpha & .5-\alpha & .25-\alpha
  \end{array}
\]
The peak is one. Both gaps have width $D/2-5000$,
$S=10^4$, $v_*=1$, $w=1$ and $G=100$ in ticks. Both test sets
are empty. On $[d-G,d)$ the two non-tall jobs cost
$.75-2\alpha>1/2$, so the right run must move in this construction.
Its new start is exactly $d-G$. The rounded load on that strip is
$1.501-2\alpha$, approaching the claimed cap $3/2+\eta$.
The single middle tick fits in the terminal spare interval.

\section{Completing the approximation}\label{sec:finish}

\begin{proof}[Proof of \cref{thm:main}]
  At each trial height the algorithm forms the reduced instances for the
  searches in \cref{tab:cases}. It stops at the first successful placement
  and expands it to a schedule of the original jobs. If there are no tall
  jobs we skip the two-gap search. In that case \cref{lem:one-long-gap}
  allows the sole gap $[0,1)$ and two empty runs.

  Let $H$ be the first trial height at least $\OPT$. To see why some
  search succeeds by this trial, take a source of normalised peak at
  most one and consider the first applicable row of \cref{tab:cases}.
  In both applications of the results of Eberle et al.\ we add the
  auxiliary job of \cref{sec:trials} if necessary and then delete it.

  \begin{enumerate}
    \item If a gap has width in $[c_0,1/2-3c_0]$, use
          Eberle et al.~\cite[Lemma~6.1]{ehrw} with $\lambda=c_0/2$.
          This lemma gives a spare interval of width $\lambda$ at demand
          one and peak $3/2$ for the augmented source.
          For this invocation take the auxiliary
          accuracy $\xi=60\lambda$ in their structural result. Then
          $\lambda\le\min\{\xi/(3(5+4\xi)),1/60\}$ and the gap lies
          strictly between $\lambda$ and $1/2-3\lambda$. The forgiving
          conclusion has no additive $\xi$ in its height. Reduce the spare
          demand to $b\le1$ and apply the fixed-width test in
          \cref{sec:dummy}.
    \item If a gap has width in $[v,c_0]$, use
          \cref{sec:intermediate}. In the remaining cases every gap is
          shorter than $v$ or longer than $1/2-3c_0$.
    \item If the gaps shorter than $v$ have total width greater than
          $u$, use the construction in \cref{sec:many}. Otherwise they
          have total width at most $u$.
    \item If there is no long gap, the total tall duration is at least
          $1-u$. Apply Eberle et al.~\cite[Lemma~4.1]{ehrw} with accuracy
          $\eta$. Indeed $u\le\eta/(5+4\eta)$. This gives the tall jobs
          as one decreasing run from zero at peak at most $3/2+\eta$.
          Rounding this run adds at most $\eta$.
    \item With one or two long gaps apply \cref{lem:one-long-gap}
          or \cref{lem:two-long-gaps}, respectively. Three long gaps
          cannot fit. The latter two lemmas and the preceding one-run case
          all use the search following \cref{lem:adaptive-sweep}.
  \end{enumerate}
  In the last two steps, \cref{lem:finite} finds the free positions
  of the runs. Expanding each level in monotone order gives the
  variation bound for \cref{lem:adaptive-sweep}. This proves that
  a search succeeds by height $H$.

  For the converse direction, every successful search gives a schedule
  at normalised peak at most $P$. The checks on the reduced instance
  guarantee the hypotheses of the relevant insertion procedure, even
  if the trial height is below $\OPT$. All jobs are restored with their
  original durations. Since we return the first success, its peak in
  the original units is at most
  \[
    PH\le (3/2+\eps/2)(1+\eps/16)\OPT\le(3/2+\eps)\OPT.
  \]

  It remains to show that the input size enters the running time
  additively. We account separately for preparing the reduced instances,
  searching them and expanding the first successful solution. Only
  the first and last of these steps need to visit the original job lists.

  We sort the jobs once by demand and once by duration, retaining their
  original indices.
  Filtering either order preserves the order for every later trial.
  There are $O(k)$ trials. Within one trial, merge the sorted demands
  with the two thresholds, the coarse grid and the $O(k)$ fine levels.
  The dyadic tests for $\gamma$ use an absolute constant number of
  scales. The tests for the adaptive cutoff of
  \cref{lem:adaptive-sweep} take one merge of the duration order
  with $O(\log(2k))$ scales, maintaining a running area sum.
  For each retained low family the reduction of
  \cref{lem:compression} takes one scan of the duration order.
  Store representative durations, demands and member lists once.
  The family and its reduction are independent of all assignments
  and all endpoint orders searched for that family. Use the specified
  upper bound on its total demand consistently.

  For \cref{lem:runspare} use the known upper bounds for the number
  of runs and levels, even if some are unused. For \cref{lem:local}
  there are $O(\log(2k))$ dyadic widths in $[v/2,c_0]$ and a constant
  number of bands per width. The upper bounds $I,R,s,C,V$ there
  are bounded by absolute constants. At each width and band make the
  refined bundles \emph{once}, before any job assignments. This takes
  one scan using type labels already computed. Append each job to
  the current bundle for its type or store it separately if over the
  cap. Even when the input has $n$ distinct durations, any sorting
  to combine identical records is performed only after this scan,
  on $\poly(k)$ records. In particular no scan
  is repeated for different choices of individuals, ordinary groups,
  configurations or trees. The few-run searches use a constant number
  of additional bundle scans at their known caps. The appendix uses
  one scan per trial up to absolute factors for its fixed $\lambda$.
  The total full-input work before expansion is bounded by
  \[
    O(n\log(n+2))+O(nk\log(2k))+\poly(k).
  \]
  If $k\log_2(2k)\le\log_2(n+2)$ the middle term is absorbed by the
  sorting bound. Otherwise $n<2^{k\log_2(2k)}$ and the middle term
  is $2^{O(k\log(2k))}$.

  After these scans each search accesses a bundle or representative
  through a record of constant size. No transition traverses its member list.
  The low-job reduction uses $\poly(k)$ representatives. The explicit
  medium jobs in the few-run search number $O(k)$. In the other
  searches the $O(k^2)$ high records include every candidate for an
  individual role. \Cref{lem:local} selects $O(k)$ of these records,
  and \cref{lem:runspare} uses a dynamic program for its intermediate
  durations. In \cref{lem:one-long-gap,lem:two-long-gaps}
  the algorithm simply assigns $O(k)$ objects to at most three runs.
  Their rounded level lengths are known exactly after assignment.
  Even if the cap $S/(10^4m)$ is extremely small, only the ratio of
  the total length to that cap enters the count. More explicitly,
  for $0<S\le1$ the first construction of \cref{lem:two-long-gaps}
  has at most $m+2\max\{1/u,10^4\}$ records and the second at most
  $20001m$. Binary and ternary assignments, respectively, suffice.
  In particular there is no search over a grid of spacing $S/(10^4m)$
  in the whole horizon. The tight tree uses only assigned level
  durations, reduced low durations, explicit medium durations and
  the stated endpoint constraints.

  These choices and the fixed-width appendix use at most
  $2^{O(k\log(2k))}$ operations before the finite search, up to
  polynomial factors in $k$. The latter search uses
  $O(k\log(2k))$ nodes and $\poly(k)$ choices per tree arc or
  load coordinate. Its cost, including all trials and all reduced
  instances, is $2^{O(k\log^2(2k))}$. Integer rounding on these
  bounded grids can also be implemented by binary search.
  Every stored assignment is checked for its required totals,
  labels, order and capacity before it can be accepted.

  We expand only the first successful placement. We traverse the member
  lists, sort within levels or columns as required and insert the omitted
  jobs. A final sweep over the endpoints checks the job multiset, horizon
  and peak. To bound the time for this step we describe how to implement
  the insertion procedures.

  For the insertion routines maintain a balanced tree of movable
  starts with job handles, and a balanced tree of endpoint changes.
  Combine all events at a tied coordinate before testing the load.
  Store subtree sums and minimum and maximum prefix sums, using
  nonempty prefixes. Range extrema and the first event in a range
  with load at most or above a threshold take $O(\log(n+2))$ time
  by testing the left endpoint and descending through subtrees
  with the appropriate prefix bounds. A positive tall jump $J$ at
  $r$ adds $J$ to the guard $v_d$ on $[r-d,r)$, clipped to the
  horizon. Thus the guarded tree needs at most two additional events
  per jump. The fixed tall load does not change during a scan.
  Each insertion or move changes a constant number of events.
  Each scan moves or inserts each movable job at most once.
  Other cursor advances end at distinct marked boundaries, skipped
  rises or piece ends. Thus the constant number of scans, expansion
  and verification together take $O(n\log(n+2))$ operations.

  Combining these costs proves the claimed bound on arithmetic
  operations and comparisons. To obtain the bit bound we also need the
  input length, since a single input number can be arbitrarily long.
  For rational input, duration sums and tree coordinates use
  sums and differences of input numbers and grid quantities.
  One may use common denominators. In the appendix, each support
  system has polynomial order in $k$ for the fixed width, with
  bounded integer matrix entries. Determinant bounds and exact
  elimination give bit lengths polynomial in $L_{\mathrm{in}}$ and $k$.
  The same is true of the area, demand and endpoint calculations.
  Absorbing polynomial factors in $k$ gives the bit bound in
  \cref{thm:main}.
\end{proof}

\appendix
\section{A spare interval of prescribed width}\label[appendix]{sec:dummy}
We give the test used in the first row of \cref{tab:cases}.
We keep the width $\lambda$ explicit so that its effect on the
exponent is visible. In \cref{thm:main} we use only $\lambda=c_0/2$.
We retain the trial normalisation and $b=b_0/H$. The remaining
notation for the packing algorithm is local to this appendix.

\begin{theorem}\label{thm:dummy}
  Let $0<\lambda\le1$ be rational. A deterministic test in normalised units
  succeeds if the original jobs and a dummy of duration $\lambda$ and
  demand $b$ admit peak at most $3/2+\eps/100$. It either fails or
  returns all original jobs at peak at most $3/2+\eps/2$.
  Including the height trials, its arithmetic operation count is at most
  \[
    O(n\log(n+2))+
      2^{\,k\log(2k)\,(2/\lambda)^{O(1/\lambda)}} .
  \]
  In particular a fixed positive width gives exponent $O_\lambda(k\log(2k))$.
\end{theorem}
An additional job of original demand $\OPT$ suffices for the promise,
since $b_0\le\OPT$. As in Algorithm~15 of Eberle et al.~\cite{ehrw},
we use the dummy interval to recover jobs omitted from a partial packing.
We first reserve time for the long jobs. Rounding their endpoints
outwards can use space needed by the short jobs. We compensate by
deleting a small amount of area in time cells whose width depends on
the duration class. A configuration linear program then distributes
the short jobs over the remaining capacity.

\begin{proof}
  Put $\tau=\lambda/1024$, $c=\lambda/4$, $\alpha=\tau/8$,
  $q=\lceil1024/(\lambda\eps)\rceil$, $a=1/q$,
  $r=\lceil1/\tau\rceil$ and $G=\lceil 2000/\tau^2\rceil$.
  Among the $r$ disjoint bands $(aG^{-i-1},aG^{-i}]$, $0\le i<r$,
  choose one of original area at most $\tau$ by averaging.
  Write $w=aG^{-i}$ and $\mu=w/G$. Set aside the jobs of this band.
  Call jobs of duration greater than $w$ long and those of duration at most
  $\mu$ short. The dummy is long.

  We first reduce the number of long jobs. Since each has duration
  greater than $w$ and the original area is at most one, the original
  long jobs have total demand at most $1/w$.
  Apply \cref{lem:compression} to the original long jobs with
  $U'=1/w$ and parameter $a$, keeping the dummy and short jobs fixed.
  Use the resulting $B_0$ and $v$. Every representative has area at least the total area of its group.
  There are at most $M=1+\lceil1/(wv)\rceil$ reduced long jobs including
  the dummy. Their smallest demand is at least $v$. In a witness their
  total area is at most $3/2+\varepsilon/100+2a<2$, so the test may
  reject if their area exceeds two. We use this placement as the
  source when constructing reservations.

  Consider first the reduced jobs of duration greater than $c$.
  They include the dummy and have total demand at most $2/c$.
  Keep both endpoints of each job of demand greater than $a$.
  For the other jobs in this class, group starts in increasing order,
  closing a group as soon as its demand reaches $a$, and move each
  start to the earliest start in its group. Independently group
  ends in decreasing order, rounding each up to its group's latest end.
  This gives intervals containing the source intervals, called
  reservations. Each endpoint order adds at most $2a$ load, and the
  number of distinct endpoints is $O(1/(ac))$. In particular the dummy
  has its original duration in this witness.

  For shorter reservations we need a finer comparison. If we group
  endpoints inside a cell shorter than the jobs, a job starting in the
  cell is still active at its right boundary. We can therefore charge
  the extra load caused by rounding starts to jobs we discard in that
  cell. We use the reflected argument for ends.
  Split the reduced jobs of duration in $(w,c]$ into classes
  $(d,2d]$ with $d=2^i w$ for $i\ge0$, truncating at $c$.
  For each class form cells of width $d$ (the last may be shorter).
  Use left-closed, right-open cells for starts and left-open, right-closed
  cells for ends. In each nonempty cell form a list of the corresponding
  endpoints, in increasing order for starts and decreasing order for ends.
  Break ties arbitrarily. Each job occurs in two lists.

  Let $F$ be the sum of demands in one list. Keep the endpoints of
  jobs of demand greater than $\alpha F/8$ exact and remove them
  from the list under consideration. Mark for deletion the initial
  segment of the remaining list up to and including the job that first
  brings its demand to $\alpha F/2$, or all of it if the threshold is
  never reached. Partition the remainder into consecutive groups,
  closing each on reaching $\alpha F/8$. Use the first endpoint in
  each group for all its members, extending their reservations.
  The last group may be smaller. Apply the rule independently to
  both endpoint orders with their original lists, then discard the
  union of all marked jobs.

  A list marks demand at most $5\alpha F/8$, so it marks area at most
  $2d(5\alpha F/8)$, at most $5\alpha/4$ times the area of its jobs.
  Summing across both orientations, the total marked area is at most
  $2(5\alpha/4)\cdot2=5\alpha\le\tau$.
  Moreover, at every time the reserved load of the surviving jobs in
  these duration classes is at most the source load of all jobs in
  the classes. To verify this, fix a time $t$.
  If an earlier start adds load, the endpoints of one group straddle
  the cut between starts at most $t$ and starts after $t$. All jobs
  in the marked prefix of that list started by $t$ and are still active
  in the source, since their durations exceed the cell width. Their
  demand is at least $\alpha F/2$ whenever any group remains.
  The extra load is at most $\alpha F/4$, half this demand.
  For delayed ends use the cut between ends strictly greater than $t$
  and ends at most $t$. Every job of the marked prefix ends strictly after $t$
  and starts by $t$, again by the cell width. The same charge
  applies. At most one group per list straddles the respective cut.
  Each marked active job is charged at most half its demand in either
  orientation, proving the pointwise claim even at ties.

  We next count how many coordinates the search will have to choose.
  There are at most $8/\alpha$ exact endpoints and $8/\alpha+1$
  group endpoints per list. Since
  $2\sum_{i:\,2^i w<c}\lceil1/(2^i w)\rceil\le8/w$,
  the number of distinct reservation endpoints including $0,1$ is at most
  \[
    B=10+12\lceil1/(ac)\rceil+
    \lceil8(16/\alpha+1)/w\rceil .
  \]
  Here each orientation for jobs longer than $c$ used at most
  $4/(ac)+1$ endpoints. Round every retained long demand up to a
  multiple of $av$. For short jobs of demand at least $\tau$, round
  up to a multiple of $a\tau$, giving at most $s=\lceil1/(a\tau)\rceil$
  positive types. Call the rounded short jobs high and the others low for this section only. The latter will use only their total area.
  Both roundings increase demand by a factor at most $1+a$.
  Writing $P_{\mathrm{res}}$ for the witness peak including short jobs gives
  \[
    P_{\mathrm{res}}\le (1+a)(3/2+\eps/100+6a)\le C:=3/2+\eps/8<2 .
  \]
  Since $w\le a$, $c=256\tau$ and $\alpha=\tau/8$,
  we have $B+s+1\le2000/(\tau w)$, so $(B+s+1)\mu\le\tau$.
  The deletions and reservations were only an existence proof.
  The search below does not need the witness or its lists.

  The search enumerates possible endpoint coordinates and then
  assigns jobs to intervals between pairs of coordinates. To bound
  the number of choices, we first move some witness endpoints earlier,
  losing at most $\tau$ in total space for short jobs.
  Let $Q=\lceil B/\tau\rceil$. In the witness order the distinct
  endpoints, including $0,1$. Between each consecutive pair put a
  forward lower bound on their difference equal to the old gap length
  rounded down to a multiple of $1/Q$. Each reservation also gives a
  forward lower bound from its start to its end equal to the duration
  of its reduced job. Replace each interior coordinate in order by
  the maximum of the lower bounds from earlier coordinates, keeping
  $0,1$ fixed. The resulting coordinates are no later than their
  source values, hence all bounds into $1$ still hold.
  In every surviving gap the same reservations are active as before,
  and at least the credited length survives. A collapsed gap had no
  credit. The total uncredited width is at most $B/Q\le\tau$.

  Every new interior coordinate is either its predecessor plus $j/Q$
  for $0\le j\le Q$, or some earlier coordinate plus the duration of a
  reduced job. Enumerate nondecreasing lists of at most $B$ coordinates
  by these rules, adjoining the fixed endpoints. Keep only lists within
  $[0,1]$, merging duplicate coordinates after generation. This takes
  at most $(Q+BM+3)^{B+1}$ choices. In particular there is no need to
  enumerate arbitrary sums of durations independently at each event.

  For each list process the reduced long jobs in a fixed order.
  The state stores the rounded reserved load on each consecutive gap,
  in units of $av$, under cap $C$. A transition chooses two list
  coordinates at distance at least the job duration and adds the
  job's rounded demand throughout that reservation. A job of duration
  at most $c$ may instead be discarded. For each load vector retain
  only the least total discarded representative area and a predecessor,
  rejecting costs above $\tau$. The area costs use unrounded demands.
  This dominance is valid because the remaining jobs are fixed and
  the short-job test depends only on the gap loads. The dummy cannot
  be discarded. The witness constructed above gives an eligible path
  whose final vector survives with cost at most $\tau$.

  A terminal vector determines the capacity left for short jobs.
  Index the rounded high short demands by $d_t$. Compute their
  duration totals $P_t$ and the area $A_0$ of the low short jobs
  once per trial. For each terminal vector take one band per gap,
  with that gap's width and capacity $C$ minus its reserved load.
  An additional external band of width $\tau$ and capacity $C$
  accounts for the time lost in moving the endpoints.

  For a band $j$ of width $W_j$ and capacity
  $b_j$, a configuration $z$ is a nonnegative integer vector satisfying
  $\sum_t d_t z_t\le b_j$. Test
  \[
    \sum_z x_{jz}=W_j,\qquad
    \sum_{j,z}z_t x_{jz}=P_t,\qquad x_{jz}\ge0,\qquad
    A_0+\sum_t d_tP_t\le\sum_j b_jW_j .
  \]
  The first equations hold for each band and the second for each type.
  In the witness cut the old short-job schedule at reservation events.
  Place the credited part of each gap into its new gap, and concatenate
  the uncredited tails in the external band. Unused lengths take the
  empty configuration. The resulting fractional allocation proves
  feasibility, including the area test.

  Each configuration has at most $\lfloor2/\tau\rfloor$ lanes.
  Enumerate all columns, using only configurations feasible for the
  corresponding band. The equation matrix is integral with entries
  bounded by $2/\tau$. If feasible, the system admits a solution with at most $B+s+1$
  linearly independent positive columns. Indeed, while they are
  dependent, move along a nonzero dependence, choosing its sign to
  decrease some component, until one vanishes. Enumerate supports
  of at most this size, and test the independent ones by Gaussian
  elimination and a nonnegativity check. The scalar area test is
  independent of the support. Any feasible support and its retained
  predecessor path suffice for the recovery bounds below. Stop
  searching at the first such certificate. All remaining operations
  on the original job lists occur only once.

  Concatenate the configurations within each band. For every high
  short type concatenate its original jobs and cut that list to the
  lengths of its lanes. Discard a whole job if cut by a lane boundary
  or if assigned to the external band. Charge each cut job to the
  first lane end it crosses. The sum of lane demands in a configuration
  is at most $C$, so these jobs and the uncut external jobs have total
  area at most $C((B+s+1)\mu+\tau)\le4\tau$.

  The rectangles above the lanes in the real bands have total area
  at least $A_0-C\tau$. Their widths sum to one and their heights
  are at most $C$. Fill them in sequence by Next Fit Decreasing Height~\cite{coffman}.
  For a rectangle of width $x$ and height $y$, if jobs remain after
  it, the area used is at least $xy-\mu y-\tau x$. Indeed the bound
  is trivial if $x\le\mu$ or $y\le\tau$. Otherwise all closed
  shelves occupy width greater than $x-\mu$, and each shelf has
  every job at least as high as the first job of the next shelf.
  If the next shelf would exceed $y$, summing these lower bounds
  gives area at least $(x-\mu)(y-\tau)$.
  The unplaced low short area is therefore at most
  $C\tau+C(B+s+1)\mu+\tau\le5\tau$.

  We now recover the schedule. The remaining area bounds are chosen
  so that all discarded or unplaced jobs fit in the dummy interval.
  Use the beginning of each reservation for its reduced job, restore
  the original demands and replace retained groups by their members.
  Put the initially saved small-demand jobs at zero, increasing the
  peak by at most $a/2$. The remaining jobs consist of the discarded
  duration band, discarded representatives expanded to original jobs,
  and unplaced short jobs. They have duration at most $c$, demand at
  most $b$ and total area at most $11\tau$. Sort them by decreasing
  duration and fill columns to height $b$, starting a new column as
  soon as the next job fails to fit. The first column has width at most $c$.
  For each subsequent column of width $p$, its first job and all jobs
  of the preceding column have combined demand greater than $b$ and
  durations at least $p$. Each job is charged at most twice, so the
  total width is at most $c+22\tau/b\le\lambda$.
  Replace the dummy by these columns within
  its actual interval. This proves soundness at peak
  $C+a/2\le3/2+\eps/2$.

  To finish, we express the cost of the search in terms of the
  duration threshold $w$.
  Put $Y=1/w$. We have $Y\le qG^r\le k(2/\lambda)^{O(1/\lambda)}$.
  The quantities $B,M,1/(av),Q,s$ are bounded by absolute polynomials
  in $Y$, and $B=O(Y/\tau)$. Thus the number of lists times the
  number of load vectors per layer is $2^{O(B\log(2Y))}$.
  A configuration has at most $2/\tau$ lanes, so the LP has at most
  $(B+1)(s+1)^{O(1/\tau)}$ columns. Support enumeration with exact linear algebra costs
  $2^{O((B+s+1)\log(2Y)/\tau)}$ operations. This is bounded by
  $2^{k\log(2k)(2/\lambda)^{O(1/\lambda)}}$ as claimed.
  These estimates have absolute constants.
  Sort the jobs once by demand and once by duration in $O(n\log(n+2))$
  time. In each trial merge the $r$ band boundaries with the sorted
  durations and the $s$ short demand levels with the sorted demands.
  Grouping takes one more scan of the duration order. All reduced long
  jobs are already bounded in number by $M$, so their numerical rounding
  is parameter work. In the single recovery, use one cursor per high
  short type for the lane cuts and a single cursor in decreasing
  demand order for the low short jobs. Each step consumes a job or
  ends a lane, shelf or rectangle, and each nonempty shelf starts
  with a new job. This costs $O(n)$ plus parameter work, with one
  final duration sort or filtered pass for the columns.
  This gives $O(nk)$ additional scan work over all trials.
  If $k>\log_2(n+2)$ this is $2^{O(k)}$, and otherwise it is
  $O(n\log(n+2))$. This proves \cref{thm:dummy}.
\end{proof}

\section*{Declaration of Generative AI Use}

The authors used OpenAI's Codex to help develop the algorithm and its proofs,
search for counterexamples, design and run computational checks, and draft
and revise this manuscript.

\clearpage
\printbibliography
\end{document}